\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}

\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{introthm}{Theorem}

\title{Close pairs in free motion and under Newtonian gravity}
\author{Teo, Chat and Claude}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We count close pairs of particles in 3 dimensions. In free motion the law of the closest pair at the first overtaking depends on whether the map loses rank along a plane, along a line or at an isolated point. In the last case we compute the delay before the folds affect this law. For the Newtonian $N$-body problem with independent Gaussian positions and velocities, the mean square radius and the number of close pairs can increase together. We compare the same particles with and without gravity and obtain Brownian finite-dimensional limits for the fluctuations of the pair count. At the usual neighbor distance nearly all the partners can change while the list of neighbors with negative internal energy stays the same. We also follow neighbors with velocities sampled from a smooth field with small independent errors. Our results for the exact Newtonian particle system concern shrinking time intervals.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Arnold begins his discussion of the distribution of matter in \emph{Catastrophe theory} \cite{Arnold} by dispensing with gravitation. This looks like a considerable saving. The equations of motion have the pleasant solution
\[
 x(t)=q+t v .
\]
Can anything interesting still happen?

Imagine a long line of cars on an empty road. Each driver chooses a speed and sticks to it. We allow the cars to pass through one another, a convention which simplifies the mechanics considerably. If the drivers toward the back have chosen their speeds well, there comes a moment when several cars are side by side. What interests us is how many of them can be found within a very short distance of one another.

Here is the same question in 3 dimensions. Take $N$ particles and count
\[
 K_N(t,r)=\#\{i<j:|x_i(t)-x_j(t)|\le r\},\qquad
 C_N(t,r)=\frac{K_N(t,r)}{\binom N2}.
\]
It matters very much how we choose the velocities. In Arnold's example there is a smooth field $u$, and $v=u(q)$. A whole interval of initial positions can be mapped to a very short interval. The density becomes infinite at a fold. If the velocities are drawn independently from a common law, independently of the positions, the new density is bounded by the maximum of the old one.

Arnold's example belongs to a long story. Zel'dovich \cite{Zel} proposed to follow the matter of the early universe by exactly this kind of free motion, with the velocity given by the gradient of a Gaussian potential. Where the map folds, thin dense sheets appear, the famous pancakes. Doroshkevich \cite{Doro} computed the joint law of the 3 eigenvalues of the deformation tensor, and Arnold, Shandarin and Zel'dovich \cite{ASZ} classified the singularities in dimensions 1 and 2. The caustics themselves remain of interest. Hogan \cite{Hogan} and White and Vogelsberger \cite{WV} studied the annihilation of dark matter particles there, and Saga, Colombi and Taruya \cite{SCT} computed the gravitational field near the first shell crossing.

A different question is how much matter ends up in each condensation. Press and Schechter \cite{PS} proposed a law for the masses of gravitational condensations, starting from Gaussian initial fluctuations and a collapse threshold taken from the spherical model. Bond, Cole, Efstathiou and Kaiser \cite{BCEK} obtained its factor of $2$ from the first passage of a Brownian path.

A large literature followed, including our recent paper \cite{SN}, where the Press-Schechter law for white noise is derived in a Newtonian particle model of supernova ejecta. There the particles in a ball are marked, and a weighted count of close pairs decides when the ball has begun to shrink.

Close pairs also have a history of their own in probability. For independent points the number of very close pairs has Poisson limits, see Silverman and Brown \cite{SB} and Kanagawa, Mochizuki and Tanaka \cite{KMT}. The number of pairs within a given distance is a $U$-statistic, with the basic decomposition due to Hoeffding \cite{Hoeff}. Hall \cite{Hall} proved a central limit theorem in the degenerate case relevant at small distances.

Here we start with 2 questions suggested by these calculations. How many close pairs can the initial velocities produce all by themselves? And if we switch on gravity and find more close pairs, do the partners stay together? We can ask both questions without having to say where one piece of the cloud ends and another begins. We answer the first one for free motion, where the answer depends on the geometry of the first singularity. For the second one we use the exact Newtonian $N$-body problem over short times, and compare the same cloud with and without gravity.

\medskip

For our version of the first experiment take a point $q=(x,y)\in\mathbb R\times\mathbb R^2$ with a twice continuously differentiable density $\rho$ of compact support. Give it velocity $(x^3-x,0,0)$. At time $t$ the point is at
\[
 \big(tx^3+(1-t)x,y\big).
\]
There is a first overtaking at $t=1$ in the sense that the map first loses rank there, and for $t>1$ there is a region with 3 inverse images. With independent copies of $q$, what is the probability that a pair is close?

\begin{introthm}
Let $p_t(r)$ be the probability that $2$ independent particles in this cubic experiment are within distance $r$ at time $t$. If $\rho$ is positive near the origin, then for each fixed $t$ sufficiently close to $1$, as $r\downarrow0$ we have
\[
 p_t(r)\sim
 \begin{cases}
 c_t r^3 & t<1,\\
 c_1 r^{8/3} & t=1,\\
 c_t r^3\log(1/r) & t>1,
 \end{cases}
\]
with explicit positive constants. At the respective distances $aN^{-2/3}$, $aN^{-3/4}$ and $a(N^2\log N)^{-1/3}$, for fixed $a>0$, the number of close pairs converges to a Poisson variable.
\end{introthm}

One can therefore detect the first overtaking by watching the closest pair. We will also let the observation time approach $1$ as the measuring distance tends to zero, and add an independent random velocity to each particle. The 2 perturbations enter on different scales. For distance $r$, the time scale is $r^{2/3}$ and the velocity scale is $r$.

The cars in our example have been exceptionally well organized. On the whole plane $x=0$ the Jacobian vanishes at the same instant. Replace $x^3-x$ in the velocity by $x^3-x+xy_1^2$. The first singularity now occurs along a line and $r^{8/3}$ becomes $r^3\log(1/r)$. Add $xy_2^2$ as well and the first singularity occurs at a single point. The power is back to $r^3$, with no logarithm. In this last case we shall see a delay of order $1/(\log N)^2$ before the closest pair registers the overtaking.

\medskip

Now switch on gravitation. We must first ask whether the motion exists. Collisions occur only for a set of initial data of measure zero, by Saari \cite{Saari} and Fleischer and Knauf \cite{FK}. Xia \cite{Xia} showed that for $5$ or more bodies there are also solutions which escape to infinity in finite time without any collision. Saari \cite{Saari77} proved that these are exceptional for $4$ bodies, and the question is open beyond. For large $N$ one usually replaces the particles by a continuous density, solving the Vlasov-Poisson equation, which has global classical solutions by Pfaffelmoser \cite{Pf} and Lions and Perthame \cite{LPe}. Lazarovici and Pickl \cite{LP} and Feistl-Held and Pickl \cite{FP} derived this equation from the particle system, with a force modified at short distances. The short distances are exactly where the close pairs live.

Take $N$ masses $1/N$ in $\mathbb R^3$, with gravitational constant $1$, and solve
\[
 x_i''(t)=\frac1N\sum_{j\ne i}\frac{x_j(t)-x_i(t)}{|x_j(t)-x_i(t)|^3}.
\]
Give the particles independent positions $X_i$ and velocities $V_i$, with
\[
 X_i\sim{\cal N}(0,I_3),\qquad V_i\sim{\cal N}(0,\sigma^2I_3).
\]
There is no preferred direction and no systematic initial expansion or contraction. Which way will the cloud go?

Let $I_N(t)$ be the mean square distance to the center of mass. One might expect that an increase of $I_N$ would be accompanied by a decrease in the number of close pairs. In a whole interval of velocity variances the opposite happens.

\begin{introthm}
For the independent Gaussian data and Newtonian motion above, suppose that
\[
 \frac1{6\sqrt\pi}<\sigma^2<\frac4{9\sqrt{3\pi}} .
\]
There is a distance $r_*>0$ such that for any fixed $0<r<r_*<R$ and $T=N^{-1/3}$ we have
\[
 I_N(T)>I_N(0),\qquad C_N(T,r)>C_N(0,r),\qquad C_N(T,R)<C_N(0,R)
\]
simultaneously with probability tending to $1$. The motion exists without collision up to $T$ on events of probability tending to $1$.
\end{introthm}

We observe the same cloud twice. For instance, for $\sigma^2=0.12$ the separating distance is about $1.9554$. The proof gives the leading term of the change at each distance and applies more generally to $T=N^{-\alpha}$ with $2/7<\alpha<1/2$. The exponent $2/7$ is sharp for our method, which compares all the trajectories with free lines: below it, the smooth part of the field already bends some close pairs by more than their free distance of closest approach. This gives us positive observation times for the exact inverse-square force, without altering the law at short distances. The time interval decreases with $N$. Over such an interval each particle mostly feels the smooth mean field, together with the fluctuating force of its nearest neighbors, whose law goes back to Holtsmark, see Chandrasekhar \cite{Chandra}.

The lower endpoint has a simple meaning. At $\sigma^2=1/(6\sqrt\pi)$ twice the kinetic energy balances the potential energy, which is the classical virial condition, see Binney and Tremaine \cite{BT}, and $I_N$ has no term of order $T^2$. Above this virial value the cloud expands. The upper endpoint is a threshold for clustering at small distances. For a general initial profile $\rho$ the ratio of the 2 thresholds is
\[
 Q(\rho)=\frac{12\pi\int\rho^3}{\int|\nabla\rho|^2\int\!\!\int\rho(x)\rho(y)|x-y|^{-1}\,dx\,dy},
\]
which equals $8/(3\sqrt3)\simeq1.54$ for the Gaussian. We show that $Q$ takes arbitrarily small and arbitrarily large values. With independent velocities, a flat-topped cloud in virial equilibrium loses close pairs at small distances, while a cloud with a dense core gains them. Over longer times the relaxation of an initially uniform sphere, as the velocity dispersion varies, was studied numerically by Sylos Labini \cite{Sylos}.

There is a small trap in the problem. Fix $N$ and the measuring distance $r>0$. Almost surely, all the time derivatives of $C_N(t,r)$ at zero vanish. Indeed we must wait for the first pair to cross the prescribed distance. We have to follow the particles long enough to see the crossings, and accurately enough to count them.

Here is a second way to make the experiment. Make a copy of the initial cloud and let the copy move freely. Write $C_N^0(t,r)$ for the fraction of close pairs in this copy.

\begin{introthm}
With independent Gaussian positions and velocities as above, any fixed $\sigma>0$ and $T=N^{-1/3}$, we have
\[
 C_N(T,r)>C_N^0(T,r)
\]
with probability tending to $1$ for each fixed $r>0$. This also holds for $r=N^{-3/10}$, where the probability that $C_N(T,r)>C_N(0,r)$ tends to $1/2$.
\end{introthm}

For a fixed observation time we prove the analogous inequality for the continuous cloud, and for particles with a force modified below $N^{-\beta}$, $1/3<\beta<5/12$. For the exact force we reduce the question to a weak form of the mean field limit, and we explain why this weak form is the right one. Close encounters make the particle system exponentially unstable, although at a moderate rate, as measured by Goodman, Heggie and Hut \cite{GHH}. In direct simulations with the exact force at $t=0.3$, with up to $4000$ particles, the excess over the free copy agrees with the continuous prediction at all the tested distances.

To understand the last assertion we need to see the fluctuations. Write $\Delta C_N(t,r)=C_N(t,r)-C_N(0,r)$. Pair crossings in opposite directions enter this difference with opposite signs. At a certain distance the statistical error is of the same order as the systematic change.

\begin{introthm}
In the Gaussian Newtonian experiment with $\sigma>0$, put $T=N^{-1/3}$ and $r=a N^{-1/4}$ with $a>0$ fixed. For $0\le s\le1$ we have
\[
 \frac{\Delta C_N(sT,r)}{T^2 r^3}
 \ \longrightarrow\
 \frac{s^2}{4\sqrt\pi}\left(\frac4{9\sqrt{3\pi}}-\sigma^2\right)
 +\frac1{a^2}\sqrt{\frac{2\sigma}{\pi}}\,W_s
\]
in finite-dimensional distributions, where $W$ is standard Brownian motion. Distinct fixed values of $a$ give independent Brownian motions in the joint limit.
\end{introthm}

Here is a difficulty with counting pairs. We could have exactly the same number of close pairs in 2 photographs and have no pair in common. So let us write down the names of the 2 partners each time. We make a second, shorter list by requiring in addition that the internal energy of the pair be negative. For our masses this amounts to
\[
 |x_i-x_j|\,|x_i'-x_j'|^2<4/N .
\]
The factor $4$ comes from the reduced mass $1/(2N)$ of the pair.

\begin{introthm}
For the independent Gaussian Newtonian experiment take $\sigma,R>0$, $T=N^{-3/10}$ and count neighbors within $RN^{-1/3}$. The numbers of pairs at $0$ and $T$ are both asymptotic in probability to $NR^3/(12\sqrt\pi)$. The fraction of the original pairs which stay within this distance throughout $[0,T]$ is asymptotic in probability to
\[
 \frac{R^3}{6\sqrt\pi\,\sigma^3}N^{-1/10}.
\]
With probability tending to one the list of close pairs with negative internal energy is identical at all times in $[0,T]$. Its size converges in law to a Poisson variable of mean $2R^{3/2}/(9\pi\sigma^3)$.
\end{introthm}

The short list can of course be empty. How can we arrange for a positive fraction of the particles to appear on it? Give nearby particles nearly equal velocities. We are back to Arnold's idea of a velocity field. With independent errors of order $N^{-1/3}$ added to such a field we compute the limiting fraction, and prove that almost all the qualifying pairs keep both properties over a short interval. Following them for a time independent of $N$ is another matter.

The paper is organized as follows. Sections 1-3 deal with free motion, overtaking and folds. Section 4 introduces the Newtonian experiment. Sections 5-7 treat close passages and the change in the pair count. Section 8 compares gravity with free motion, including a fixed time result for the continuous cloud and a discussion of the exact force at a fixed time. Section 9 deals with other densities, and compares the clustering threshold with virial equilibrium. Section 10 deals with fluctuations. Sections 11-12 follow the individual partners.

\section{Particles in free motion}

To make the road experiment precise, we must specify how a driver chooses a speed. Neighboring drivers might be following the same instructions, or they might choose their speeds independently.

Take independent samples $(Q_i,V_i)$ from a probability law on $\mathbb R^3\times\mathbb R^3$. For the moment all particles travel in straight lines at constant speeds. A useful way to specify the law is to choose a density $\rho$ for $Q$ and set
\[
 V=u(Q)+\varepsilon W,
\]
where $u$ is a given velocity field and $W$ has density $g$ and is independent of $Q$. The parameter $\varepsilon\ge0$ measures how much freedom 2 particles at the same place have to choose different velocities.

\begin{prop}
At $t>0$ the law of $Q+tV$ is the image of $\rho(q)\,dq$ by $q\to q+tu(q)$, convolved for $\varepsilon>0$ with the density
\[
 g_{\varepsilon t}(x)=(\varepsilon t)^{-3}g(x/(\varepsilon t)).
\]
In particular when $u=0$ and $\varepsilon=1$, the spatial density satisfies $\|\rho_t\|_\infty\le\min\{\|\rho\|_\infty,t^{-3}\|g\|_\infty\}$.
\end{prop}
\begin{proof}
Condition on $Q$. The independent translation is $\varepsilon tW$. In the last case
\[
 \rho_t(x)=\int\rho(x-tv)g(v)\,dv
 =t^{-3}\int \rho(y)g((x-y)/t)\,dy ,
\]
which gives both bounds.
\end{proof}

With $\varepsilon=0$ we are in the setting of the first example in Chapter 9 of Arnold \cite{Arnold}. The initial data are concentrated on a graph of dimension $3$ in phase space. A distribution of independent positions and velocities with densities occupies dimension $6$. Even before we introduce gravity, these choices have different consequences.

Indeed, with a smooth field and finitely many regular inverse images, the change of variables formula gives
\[
 \rho_t(z)=\sum_{q+tu(q)=z}\frac{\rho(q)}{|\det(I_3+tDu(q))|}.
\]
This explains the interest in eigenvalues. In the approximate motion of Zel'dovich \cite{Zel} the position is $a(t)q+b(t)p(q)$. When $Dp$ is symmetric with eigenvalues $-\lambda_i$, the determinant becomes
\[
 (a-b\lambda_1)(a-b\lambda_2)(a-b\lambda_3).
\]
For $a,b>0$ and $a/b$ decreasing from a large value, it is the largest positive eigenvalue that determines the first vanishing at a given label. Even if one only asks when concentration begins, one has to look at the different directions.

Doroshkevich \cite{Doro} takes random perturbations of density and velocity as functions of position. He computes the joint density of the 3 ordered eigenvalues of a Gaussian deformation tensor. It contains the factor
\[
 (\lambda_1-\lambda_2)(\lambda_1-\lambda_3)(\lambda_2-\lambda_3).
\]
The probability that the largest eigenvalue exceeds a threshold then enters the computation of a compressed fraction. Arnold, Shandarin and Zel'dovich \cite{ASZ} study the geometry of the concentrations in dimensions 1 and 2. In these problems one can choose an entire field at random and then follow it. Drawing a fresh velocity at every particle, independently of position, gives a different law.

\begin{defn}
For $N$ particles at $Y_1,\ldots,Y_N$ in $\mathbb R^3$ let
\[
 K_N(r)=\sum_{i<j}{\bf1}_{\{|Y_i-Y_j|\le r\}},\qquad C_N(r)=K_N(r)/\binom N2 .
\]
We call these the number and the fraction of close pairs at distance $r$. We include time as an extra argument whenever the positions vary.
\end{defn}

When the $Y_i$ are independent with the same law, the expectation of $C_N(r)$ is $p(r)=P(|Y_1-Y_2|\le r)$. For a square integrable density $f$ we have
\[
 \lim_{r\downarrow0}\frac{p(r)}{4\pi r^3/3}=\int f^2 .
\]
Indeed the difference density $h\to\int f(z)f(z+h)\,dz$ is continuous at zero by continuity of translations in $L^2$. A fold will take us just beyond this case.

The limit theory of rare pairs goes back in particular to Silverman and Brown \cite{SB}. Kanagawa, Mochizuki and Tanaka \cite{KMT} treat minimum distances for square integrable densities in arbitrary dimension and give one-dimensional examples with singular densities. Here is the elementary estimate we will use, allowing the common law to change with $N$.

\begin{lem}\label{rare}
For independent points of common law $\mu_N$ let $p_N=P(|Y_1-Y_2|\le r_N)$ and $b_N=\sup_z\mu_N(B(z,r_N))$, with closed balls. If
\[
 \binom N2 p_N\to\lambda<\infty,\qquad Nb_N\to0,
\]
then $K_N(r_N)$ converges in law to a Poisson variable of mean $\lambda$. In particular the probability that the minimum distance exceeds $r_N$ tends to $e^{-\lambda}$.
\end{lem}
\begin{proof}
Expand the factorial moment of order $m$ as a sum over ordered lists of distinct unordered pairs. Draw an edge for each pair. The lists on $2m$ different labels contribute $(N)_{2m}p_N^m/2^m\to\lambda^m$, where $(N)_j=N(N-1)\ldots(N-j+1)$. For a graph with $l$ vertices and $c$ components choose a spanning tree in each component and discard the other constraints. Pay $p_N$ for the first edge of each tree and at most $b_N$ for each additional vertex by conditioning on its parent. The contribution for this graph is bounded by
\[
 C_m (N^2 p_N)^c (Nb_N)^{l-2c}.
\]
As soon as a label is shared, $l>2c$. Thus only the disjoint pairs remain. The factorial moments determine the Poisson law and the last assertion follows by taking the probability of zero.
\end{proof}

For a bounded density the lemma applies with $r_N=aN^{-2/3}$ and gives mean $(2\pi/3)a^3\int f^2$. The distance from a typical particle to its nearest neighbor has a different scale. Given a position $x$ with $f$ continuous and positive there, the chance of no other particle within $aN^{-1/3}$ tends to $\exp(-4\pi a^3 f(x)/3)$ by the binomial formula.

\section{The first overtaking}

Let $Q=(X,Y)$ have density $\rho\in C_c^2(\mathbb R^3)$ with $X$ real and $Y$ two-dimensional. Consider the field $u(x,y)=(x^3-x,0,0)$. Motion is free. At time $t$ the random point is
\[
 (f_t(X),Y),\qquad f_t(x)=(1-t)x+tx^3 .
\]
This example has one active coordinate. The 2 transverse coordinates matter for the distance between 2 particles. In the figure the horizontal coordinate is the initial $x$ and the vertical coordinate is $f_t(x)$. The dots mark labels arriving at zero.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \sh/\ttt/\tit in {0/0.5/{1/2},5.05/1/{1},10.1/2/{2}} {
 \begin{scope}[shift={(\sh,0)},x=1.86cm,y=1.38cm]
 \draw[->,gray] (-1.12,0) to (1.16,0) node[below,black,font=\small] {$x$};
 \draw[->,gray] (0,-1.02) to (0,1.14);
 \draw[blue!58!black,very thick,domain=-1:1,samples=87,smooth] plot (\x,{(1-\ttt)*\x+\ttt*\x*\x*\x});
 \fill[magenta!85!black] (0,0) circle[radius=1.9pt];
 \node at (0,-1.32) {$t=\tit$};
 \end{scope}
}
\begin{scope}[shift={(10.1,0)},x=1.86cm,y=1.38cm]
 \foreach \a in {-0.707107,0.707107} \fill[magenta!85!black] (\a,0) circle[radius=1.9pt];
 \foreach \a in {-1,1} \draw[gray,dashed] (-1.02,{\a*0.272166}) to (1.02,{\a*0.272166});
\end{scope}
\end{tikzpicture}
\end{center}

We first allow the time and the independent velocity error to vary with the measuring distance. Let $W,W'$ be independent with a bounded compactly supported probability density on $\mathbb R^3$, independent of the labels. Put
\[
 A_0=\int_{\mathbb R^2}\rho(0,y)^2\,dy,\qquad
 L_\lambda(u)=u^3-\lambda u,\qquad [s]_+=\max\{s,0\}.
\]
For $\lambda\in\mathbb R$ and $\eta\ge0$ define
\[
 J(\lambda,\eta)=\int_{\mathbb R^2}
 E\left(\left[1-\left(L_\lambda(u)-L_\lambda(v)+\eta(W_1-W'_1)\right)^2\right]_+\right)\,du\,dv .
\]
Only the first component of the velocity error appears in this formula.

\begin{thm}\label{cubic}
Give independent particles of density $\rho$ the velocities $u(Q)+\eta rW$, with independent errors. At time $t=1+\lambda r^{2/3}$ the probability $p_t(r)$ that $2$ particles are within $r$ satisfies
\[
 \lim_{r\downarrow0} r^{-8/3}p_t(r)=\pi A_0 J(\lambda,\eta).
\]
For $r=a N^{-3/4}$, $a>0$, the number of such pairs converges in law to a Poisson variable of mean $\pi a^{8/3}A_0 J(\lambda,\eta)/2$.
\end{thm}
\begin{proof}
Write the 2 labels as $(x,y)$ and $(x',y')$ and make the substitutions
\[
 x=r^{1/3}u,\qquad x'=r^{1/3}v,\qquad y'=y+rz .
\]
They cost $r^{2/3}$ in the first coordinates and $r^2$ in the other 2. Now $f_t(r^{1/3}u)/r=tu^3-\lambda u$. The condition on the limiting distance becomes
\[
 \big|L_\lambda(u)-L_\lambda(v)+\eta(W_1-W'_1)\big|^2
 +|z-\eta(W_\perp-W'_\perp)|^2\le1,
\]
where the subscript $\perp$ denotes the 2 transverse coordinates. The boundary has zero measure in $z$. Integration in $z$ gives the area of a disc, independent of the translation of its center. The product of the original densities tends to $\rho(0,y)^2$.

To justify integration of the limit, $y$ and $z$ remain in bounded sets. The inequality for the first coordinate implies
\[
 |u-v|\,|t(u^2+uv+v^2)-\lambda|\le C .
\]
Outside a fixed disc this requires $|u-v|\le C/(u^2+v^2)$. The strip so obtained has finite area, as is seen by integrating in the 2 coordinates $u+v$ and $u-v$. This proves the first assertion by dominated convergence.

For the second, condition on the velocity error. The inverse image under $f_t$ of an interval of radius $r$ about $b$ has length at most $C r^{1/3}$ for $t$ near $1$. Indeed factor $f_t(x)-b$ over $\mathbb C$. At least one of the 3 distances to its roots is at most $(r/t)^{1/3}$. The transverse area costs at most $\pi r^2$, hence $b_N\le C r^{7/3}$ in Lemma \ref{rare}. At the stated radius $N r^{7/3}\to0$.
\end{proof}

We give the constant at the first overtaking in familiar terms. Write $\mathrm{B}(p,q)=\int_0^1 v^{p-1}(1-v)^{q-1}\,dv$ for the beta integral.

\begin{cor}
For the unperturbed motion at $t=1$ we have
\[
 p_1(r)=\frac{3\pi}{4}\,\mathrm{B}(1/3,1/3) A_0 r^{8/3}+o(r^{8/3})
\]
as $r$ decreases to zero.
\end{cor}
\begin{proof}
In $J(0,0)$ put $s=u^3$ and $h=v^3-u^3$. The integral in $s$ involves
\[
 \int_{\mathbb R}|s(s+h)|^{-2/3}\,ds
 =3\,\mathrm{B}(1/3,1/3)|h|^{-1/3},\qquad h\ne0 .
\]
Indeed scaling leaves 3 intervals separated by the 2 roots, each giving the same beta integral by a linear or fractional linear substitution. The Jacobian contributes $1/9$, and $\int_{-1}^1(1-h^2)|h|^{-1/3}\,dh=9/4$. The result follows from Theorem \ref{cubic}.
\end{proof}

\section{Pairs near a fold}

Keep the law of $(X,Y)$ of Section 2. For fixed $0\le t<1$, the map $f_t$ has derivative bounded below by $1-t$. The new density is bounded and changing variables in its squared integral gives
\[
 p_t(r)=\frac{4\pi r^3}{3}\int_{\mathbb R^3}
 \frac{\rho(x,y)^2}{1-t+3tx^2}\,dx\,dy+o(r^3).
\]
This explains the first line of Theorem A. After the first overtaking, the 2 roots of $f_t'$ are simple and the answer changes again.

It is helpful to begin with the single fold $(x,y)\to(x^2,y)$. The singular density on one side of the fold is proportional to the inverse square root of the distance from it. Squaring the density suggests a logarithm. A related logarithm occurs in the study of particle annihilation at caustics by Hogan \cite{Hogan} and by White and Vogelsberger \cite{WV}. Here we count distinct pairs at a positive distance resolution. There are 2 small parameters, the measuring radius and the spread of the particles.

\begin{prop}\label{singlefold}
For independent copies of $(X^2,Y)+\varepsilon W$, with the densities of Section 2, the probability of a separation at most $r$ is
\[
 \frac{4\pi r^3}3\left(A_0\log\frac1{\max\{r,\varepsilon\}}+O(1)\right)
\]
uniformly as $r,\varepsilon\to0$, allowing $\varepsilon=0$.
\end{prop}
\begin{proof}
Before the translation the density vanishes for $s<0$, and for $s>0$ it is
\[
 f(s,y)=\frac{\rho(\sqrt s,y)+\rho(-\sqrt s,y)}{2\sqrt s}
 =\rho(0,y)\frac{{\bf1}_{\{0<s<1\}}}{\sqrt s}+R(s,y)
\]
with a bounded remainder of compact support. Thus the density $p(h,z)$ of the difference of 2 such points satisfies
\[
 p(h,z)=A(z)\log(1/|h|)+O(1),\qquad
 A(z)=\int \rho(0,y)\rho(0,y+z)\,dy ,
\]
uniformly for $0<|h|<1/2$ and small $z$. Indeed each term containing the remainder is bounded. The integral of the 2 singular factors is
\[
 \int_0^{1-|h|}\frac{ds}{\sqrt{s(s+|h|)}}
 =2\log\frac{1+\sqrt{1-|h|}}{\sqrt{|h|}} .
\]

Let $U$ be uniform in the unit ball, independent of the 2 errors. The desired probability divided by the ball volume equals
\[
 E\big(p(rU-\varepsilon(W-W'))\big).
\]
Put $m=\max\{r,\varepsilon\}$. After division by $m$ the first coordinate of the argument has bounded support and a uniformly bounded density. Indeed at least one of $U_1,W_1$ has coefficient of absolute value one, and we may condition on the other summands. Its absolute logarithm therefore has bounded expectation. Since $A(z)=A_0+O(|z|)$ and $|z|\le Cm$, we obtain the formula.
\end{proof}

In particular the logarithm stops growing once our resolution is finer than the spread of the particles. Here is the calculation for both folds of the original example.

\begin{thm}\label{twofold}
Fix $t>1$ and let $b=\sqrt{(t-1)/(3t)}$. For the positions $(f_t(X),Y)+t\varepsilon W$ put
\[
 A_t=\frac{\int_{\mathbb R^2}\big(\rho(b,y)^2+\rho(-b,y)^2\big)\,dy}
 {\sqrt{3t(t-1)}}.
\]
Then the probability of distance at most $r$ is
\[
 \frac{4\pi r^3}3\left(A_t\log\frac1{\max\{r,\varepsilon\}}+O_t(1)\right)
\]
as $r,\varepsilon\to0$. For $r=a(N^2\log N)^{-1/3}$ and $\varepsilon=N^{-\beta}$ with fixed $a,\beta>0$ the count converges in law to a Poisson variable of mean
\[
 \frac{2\pi}3 a^3 A_t\min\{2/3,\beta\}.
\]
For $\varepsilon=0$ use the same formula with the minimum replaced by $2/3$.
\end{thm}
\begin{proof}
At $b$ we have $f_t(b+h)-f_t(b)=h^2(3tb+th)$. The local coordinate $h\sqrt{3tb+th}$ puts this map in the form of a square. The density of the new label at zero is $\rho(b,y)/\sqrt{3tb}$. At $-b$ the same argument gives a reflected square with coefficient $\rho(-b,y)/\sqrt{3tb}$. The 2 critical values are distinct. Take smooth cutoffs equal to one near the critical points, with the 2 images disjoint. The remaining density is bounded and has compact support.

Consequently, near zero in the difference variable, the 2 singular parts contribute separately as in Proposition \ref{singlefold}. Their cross terms vanish there and terms involving the bounded density cost $O_t(1)$ in the difference density. Use $3tb=\sqrt{3t(t-1)}$ and absorb the fixed factor $t$ in the logarithmic error. The estimates are for fixed $t>1$ and need not be uniform as $t$ decreases to one.

For the Poisson assertion, a ball of radius $r$ has mass at most $C_t r^{5/2}$ before the independent translation, by integration of the inverse square root over a length $2r$ and the bound on transverse area. The estimate persists under averaging over translations. Thus $Nr^{5/2}\to0$ suffices for the second bound of Lemma \ref{rare}. The first follows by dividing the logarithm by $\log N$.
\end{proof}

The bounded density calculation before overtaking, Theorem \ref{cubic} and Theorem \ref{twofold} prove Theorem A. Positivity near the origin ensures positive constants on both sides for times close enough to one. We next vary the way the longitudinal velocity depends on the transverse coordinates.

\subsection*{A plane, a line or a point?}

In our first example the map loses rank along an entire plane. What if the velocity varies across the plane? A related cubic with transverse quadratic terms occurs in the local analysis of shell crossing by Saga, Colombi and Taruya \cite{SCT}. Here we can use such a cubic as an exact free motion.

Write the labels as $(x,y,z)$, with $\rho\in C_c^2(\mathbb R^3)$ positive near the origin. Give them velocities $(x^3-x+xS,0,0)$, where $S$ is one of the 3 functions of $y,z$ below. At time $1$ the position is $(x^3+xS,y,z)$ and the Jacobian is $3x^2+S$. This is the first time at which it vanishes. We obtain the following orders at that instant.
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$S$ & Singular labels & Pair probability & Minimum distance scale\\
\hline
$0$ & plane & $r^{8/3}$ & $N^{-3/4}$\\
\hline
$y^2$ & line & $r^3\log(1/r)$ & $(N^2\log N)^{-1/3}$\\
\hline
$y^2+z^2$ & point & $r^3$ & $N^{-2/3}$\\
\hline
\end{tabular}
\end{center}

The first row follows from Section 2. In the last row the density of the image is square integrable, since
\[
 \lim_{r\downarrow0}\frac{p_1(r)}{4\pi r^3/3}
 =\int_{\mathbb R^3}\frac{\rho(x,y,z)^2}{3x^2+y^2+z^2}\,dx\,dy\,dz<\infty .
\]
Indeed the integral on the right is the squared norm by change of variables, and local integrability follows in polar coordinates. In the middle row the corresponding integral diverges logarithmically.

\begin{prop}
For $S=y^2$ we have
\[
 \frac{p_1(r)}{4\pi r^3/3}
 =\frac{2\pi}{3\sqrt3}\log(1/r)\int_{\mathbb R}\rho(0,0,z)^2\,dz+O(1)
\]
as $r\downarrow0$. In each row, at a fixed positive multiple of the indicated distance, the count converges to a Poisson variable with mean $\lim_{N\to\infty}\binom N2p_1(r)$.
\end{prop}
\begin{proof}
Put $\sigma=(3x^2+y^2)^{1/2}$ and $u=r^{1/3}$. Every ball of radius $r$ in physical space has mass at most $Cr^{7/3}$ in all 3 examples, by factoring the cubic at fixed transverse coordinates as in Theorem \ref{cubic}. The labels with $\sigma\le Ku$, for a large fixed $K$, have mass $O(u^2)$. Pairs with first label in this tube contribute $O(r^3)$.

Outside the tube the image density at $(s,y,z)=(x^3+xy^2,y,z)$ is $\rho(x,y,z)/\sigma^2$. Its gradient there is $O(\sigma^{-5})$ on the bounded region of interest. Indeed $\partial_s x=1/\sigma^2$ and $\partial_y x=-2xy/\sigma^2$. This bound holds throughout the ball of radius $r$ since $\sigma$ is comparable with $|s|^{1/3}+|y|$, which varies by at most $2u$. Replacing the average density in the ball by its value at the center therefore costs at most
\[
 Cr\int_{Ku}^\infty \sigma^{-5}\sigma\,d\sigma=O(1)
\]
after integration over the first label. We are left with the integral of $\rho^2/\sigma^2$ over $\sigma>Ku$. Polar coordinates in $(\sqrt3 x,y)$ give the factor $2\pi/\sqrt3$ and the logarithm $\log(1/u)$, with a bounded error by smoothness of $\rho$. Finally $Nr^{7/3}\to0$ at all 3 scales, so Lemma \ref{rare} applies.
\end{proof}

\subsection*{When does an isolated overtaking become visible?}

In the last row of the table a singularity has appeared, yet the minimum distance still has its ordinary scale. A little later there are folds. How long do we have to wait for them to make a difference? The answer involves the logarithm of the number of particles.

We give a local calculation. Write $q=(x,y)\in\mathbb R\times\mathbb R^2$ again and consider a smooth family of maps
\[
 \Phi_t(q)=(\phi_t(x,y),y),\qquad g_t(q)=\partial_x\phi_t(q).
\]
This choice of coordinates is useful even for motions in which all 3 coordinates change. Near a point of rank $2$ we can rotate physical space and take 2 regular output coordinates as 2 of the label coordinates, by the inverse function theorem. This leaves physical distances unchanged. The label density $\rho_t$ may therefore depend smoothly on time.

Work on a ball about zero with $\rho_t$ of class $C^2$ in $(t,q)$ supported in a fixed compact subset of the ball and $\rho_1(0)>0$. Suppose $g_1$ has a unique minimum $g_1(0)=0$ on the closed ball, with
\[
 H=\tfrac12 D^2 g_1(0)>0,\qquad
 \alpha=-\partial_t g_t(0)|_{t=1}>0.
\]
We take the ball small enough that $\partial_x^3\phi_t$ is bounded below by a positive constant for $t$ near $1$. Set
\[
 A=\int\frac{\rho_1(q)^2}{g_1(q)}\,dq,\qquad
 L_t=2\int_{\{g_t=0\}}\frac{\rho_t(q)^2}{|\nabla g_t(q)|}\,dS(q)
 \quad(t>1),
\]
where $dS$ is surface area. Put $L_t=0$ for $t\le1$. The integral $A$ is finite since $g_1(q)\ge c|q|^2$.

\begin{thm}\label{isolated}
For $2$ independent labels of density $\rho_t$ let $p_t(r)$ be the probability that their images under $\Phi_t$ are within distance $r$. Jointly as $t\to1$ and $r\downarrow0$ we have
\[
 \frac{p_t(r)}{4\pi r^3/3}=A+L_t\log(1/r)+o(1),\qquad
 L_t\sim \frac{4\pi\rho_1(0)^2}{\sqrt{\det H}}\sqrt{\alpha(t-1)}
\]
with the equivalent taken from above. In particular at $t=1+\lambda/(\log N)^2$ and $r=aN^{-2/3}$ the count converges to a Poisson variable of mean
\[
 \frac{2\pi a^3}3\left(A+
 \frac{8\pi\rho_1(0)^2}{3\sqrt{\det H}}\sqrt{\alpha[\lambda]_+}\right)
\]
for each fixed $\lambda\in\mathbb R$ and $a>0$.
\end{thm}
\begin{proof}
Write the 2 labels as $q\pm(d,rz)/2$, where $d$ is real and $z\in\mathbb R^2$. The volume element is $r^2\,dq\,dd\,dz$. We need $|z|\le1$ and a difference of at most $rb$ in the first physical coordinate, with $b=(1-|z|^2)^{1/2}$.

First restrict to $|d|\le Mr$ and put $d=ru$. After division by $r^3$ the limiting contribution for fixed $M$ is
\[
 \int_{|z|\le1}\int \rho_1(q)^2
 \int_{-M}^M {\bf1}_{\{|u g_1(q)+z\cdot\nabla_y\phi_1(q)|\le b\}}\,du\,dq\,dz .
\]
Indeed the boundary has zero measure in $u$ for $q\ne0$, so dominated convergence applies. As $M$ increases to infinity the interval in $u$ has limiting length $2b/g_1(q)$. Since $\int_{|z|\le1}2b\,dz=4\pi/3$, we get $4\pi A/3$.

Now take $|d|>Mr$ and set $e=rz/d$. The first physical difference is $dG(q)$, where
\[
 G(q)=\int_{-1/2}^{1/2}(\partial_x+e\cdot\nabla_y)
              \phi_t(q+v d(1,e))\,dv .
\]
We have $|e|\le1/M$ and require $|G|\le1/M$. Averaging $g_1(p)\ge c|p|^2$ along the segment gives
\[
 G(q)\ge c(|q|^2+d^2/12)-C(|t-1|+1/M).
\]
Thus for $|t-1|\le1/M$ we need only $|q|,|d|\le C_0/\sqrt M$.

Let $D_{t,d,e}(s)$ denote the density of $G(q)$ for the measure with weight
$\rho_t(q+d(1,e)/2)\rho_t(q-d(1,e)/2)$ in $dq$. Near $(t,d,e,s)=(1,0,0,0)$ this density is H\"older continuous of exponent $1/2$ in all variables. To see this, the implicit function theorem gives a smooth minimum point $q_*$ of $G$ near zero. Write $\mu=G(q_*)$. Taylor's formula gives
\[
 G(q_*+v)=\mu+v^t K(v)v,\qquad
 K(v)=\int_0^1(1-u)D^2G(q_*+uv)\,du .
\]
The matrix is positive definite near zero. The change $w=K(v)^{1/2}v$ is locally invertible and smooth in the parameters. Only this neighborhood contributes for small parameters and $s$ near zero by the preceding lower bound. If $F$ denotes the transformed weight including the Jacobian, polar coordinates give
\[
 D_{t,d,e}(s)=\tfrac12\sqrt{[s-\mu]_+}
 \int_{S^2}F\left(\sqrt{[s-\mu]_+}\,\omega\right)\,d\omega .
\]
This proves the continuity estimate. For $d=e=0$ the map $G$ is $g_t$. At a regular level the change of variables along the normal gives $2D_{t,0,0}(0)=L_t$, also true at and below time $1$ by the formula. Here $\mu=-\alpha(t-1)+O((t-1)^2)$ and at $t=1$ the transformed weight at zero is $\rho_1(0)^2/\sqrt{\det H}$. This proves the equivalent for $L_t$.

It remains to integrate over $Mr<|d|\le C_0/\sqrt M$. After division by $r^3$ the contribution is
\[
 \int_{|z|\le1}\int_{Mr<|d|\le C_0/\sqrt M}
 \int_{-b}^b D_{t,d,e}(rw/|d|)\,dw\,\frac{dd}{|d|}\,dz .
\]
Replacing the density by $L_t/2$ costs $O(\sqrt{|d|}+\sqrt{r/|d|})$ in the integrand, hence $O(M^{-1/4})$ after integration. The 2 signs of $d$ give the main term
\[
 \frac{4\pi}3 L_t\log(1/r)+O_M(L_t).
\]
For fixed $M$ the last error tends to zero. Now let $M$ tend to infinity. This gives the asserted additive error even when the logarithmic term grows without bound.

Finally at fixed $y$ the inverse image of an interval of length $2r$ has length $O(r^{1/3})$ uniformly in $t$. Indeed a set of length $l$ contains 4 points with successive gaps at least $l/8$. The third divided difference there is $O(r/l^3)$ and equals a third derivative divided by $6$. Thus $b_N\le Cr^{7/3}$, and the Poisson limit follows from Lemma \ref{rare} and $\log(1/r)\sim(2/3)\log N$.
\end{proof}

In the point example $g_t=1-t+t(3x^2+|y|^2)$, so $H=diag(3,1,1)$ and $\alpha=1$. The first loss of rank is detected by the Jacobian at once. The closest pair needs a time of order $1/(\log N)^2$ to register a change in its limiting law.

The same surface integral also gives the constant of Theorem \ref{twofold}. For $g_t=1-t+3tx^2$ the zero set consists of the planes $x=\pm b$, where $|\nabla g_t|=6tb$, and $L_t$ is exactly the coefficient $A_t$ found there.

\subsection*{Independent errors at an isolated overtaking}

What if the drivers take liberties with their instructions? We can measure how much freedom they have before the delay changes. Each image is now moved by an independent error of size $t\varepsilon$, and the pairs are counted at distance $r$. When the errors are much smaller than $r$ they cannot be seen in the count. When they are much larger, the count only sees the smoothed density, and the logarithm produced by the isolated overtaking is cut off at the scale of the errors instead of the measuring distance. The following statement says that the transition between these 2 regimes is governed by the larger of the 2 scales.

\begin{cor}\label{isonoise}
In Theorem \ref{isolated} add $t\varepsilon W$ independently to each image, where $W$ has a bounded density of compact support. Put $h=\max(r,t\varepsilon)$. The new probability satisfies
\[
 \frac{p_{t,\varepsilon}(r)}{4\pi r^3/3}=A+L_t\log(1/h)+o(1)
\]
jointly as $t\to1$, $r\downarrow0$ and $\varepsilon\to0$. For $t=1+\lambda/(\log N)^2$, $r=aN^{-2/3}$ and $\varepsilon=N^{-\beta}$ with fixed $\beta>0$, the limiting count is Poisson of mean
\[
 \frac{2\pi a^3}3\left(A+
 \frac{4\pi\rho_1(0)^2}{\sqrt{\det H}}\min\{2/3,\beta\}\sqrt{\alpha[\lambda]_+}\right)
\]
for each fixed $\lambda\in\mathbb R$ and $a>0$.
\end{cor}
\begin{proof}
Let $B$ be uniform on the unit ball and $W'$ a copy of $W$, all independent. The probability divided by ball volume is the integral against the 2 labels of the kernel
\[
 h^{-3} k\big((\Phi_t(q_1)-\Phi_t(q_2))/h\big),\qquad
 k=\text{density of }(r/h) B+(t\varepsilon/h)(W-W').
\]
Indeed the law of the difference of the errors is symmetric. The densities $k$ have a uniform bound and a common compact support since one coefficient is one. Along any sequence we can pass to a subsequence on which both coefficients converge. The densities then converge at each continuity point of the limiting density, also for moving arguments tending to that point. To see this, keep a coefficient equal to one on a further subsequence and average the corresponding density over the other variable. The density of $W-W'$ is continuous by translation in $L^1$. For the uniform ball the sphere has measure zero, and if the other coefficient tends to zero we need only avoid this sphere.

Use the coordinates $q\pm(d,hz)/2$ of the preceding proof. For $|d|\le Mh$ put $d=hu$. In the limit the kernel argument becomes
\[
 (u g_1(q)+z\cdot\nabla_y\phi_1(q),z).
\]
For $q\ne0$ this linear map of $(u,z)$ has determinant $g_1(q)>0$. Dominated convergence for fixed $M$, followed by $M\to\infty$, therefore gives $A$, since the limiting kernel has integral one.

For $|d|>Mh$ set $e=hz/d$. The compact support gives $|G|\le C/M$ and the same localization as before. In place of the integral over the unit ball we get
\[
 \int_{Mh<|d|\le C_0/\sqrt M}
 \iint k(w,z)D_{t,d,e}(hw/d)\,dw\,dz\,\frac{dd}{|d|}.
\]
Replacing $D_{t,d,e}$ by $L_t/2$ again costs $O(M^{-1/4})$, uniformly in both coefficients. Since $\int k=1$, the main term is $L_t\log(1/h)+O_M(L_t)$. The answer is independent of the limiting coefficients, so the formula holds along the original sequence. The uniform ball mass bound $Cr^{7/3}$ survives independent translations, giving the Poisson law by Lemma \ref{rare}.
\end{proof}

Thus errors smaller than the measuring distance leave the limiting law unchanged. Even larger errors decreasing as a power of $N$ preserve the time scale of the delay.

We have thus produced many close pairs with no attraction at all. What does attraction do when we give up the common velocity field?

\section{The Newtonian experiment}

Use units in which $G$, the total mass and the initial standard deviation of each position coordinate are $1$. Thus each particle has mass $1/N$. Let
\[
 X_i\sim {\cal N}(0,I_3),\qquad V_i\sim {\cal N}(0,\sigma^2 I_3),\qquad \sigma>0,
\]
with all $2N$ vectors independent. The speeds are $|V_i|$. We solve
\[
 x_i''=\frac1N\sum_{j\ne i}K(x_i-x_j),\qquad
 K(z)=-\frac z{|z|^3},\qquad x_i(0)=X_i,\quad x_i'(0)=V_i .
\]
Here $I_3$ denotes the identity matrix and $\sigma^2$ is the variance of one velocity coordinate. There is no modification of the force at any distance. We are interested in the motion of the cloud as a whole and in what happens at a smaller distance $r$. Put
\[
 \bar x=\frac1N\sum_i x_i,\qquad
 I_N(t)=\frac1N\sum_i|x_i(t)-\bar x(t)|^2,\qquad
 C_N(t,r)=\frac{1}{\binom N2}\sum_{i<j}{\bf1}_{\{|x_i(t)-x_j(t)|\le r\}} .
\]
The first quantity of interest, $I_N$, measures the size of the whole cloud. The second, $C_N$, counts pairs with a prescribed maximum separation, as a fraction of all pairs. Thus $(N-1)C_N$ is the average number of neighbors within distance $r$. We write
\[
 \Delta C_N(t,r)=C_N(t,r)-C_N(0,r).
\]
At fixed $N$ this is a step function of the distance. For a fixed $r>0$ its derivative in time at zero is almost surely zero, as are all the higher derivatives. To study this observable we must actually move the particles.

For a standard Gaussian vector $Z$ in $\mathbb R^3$ define
\[
 H(r)=P(|\sqrt6 Z|\le r),\qquad
 B(r)=\frac{8H(r)}{r^3},\qquad
 D(r)=\frac{e^{-r^2/4}}{4\sqrt\pi}\big(B(r)-\sigma^2\big).
\]
Use continuous values at zero. In particular $B(0)=4/(9\sqrt{3\pi})$. We will see where the $6$ and the $8$ come from.

\begin{thm}\label{indmain}
For the independent Gaussian data above take $T=N^{-\alpha}$ with $2/7<\alpha<1/2$. With probability tending to $1$ the trajectories exist without collision on $[0,T]$. We have
\[
 \frac{I_N(T)-I_N(0)}{T^2}\ \longrightarrow\ 3\sigma^2-\frac1{2\sqrt\pi},
 \qquad
 \frac{\Delta C_N(T,r)}{T^2r^3}-D(r)\ \longrightarrow\ 0
\]
in probability. The second assertion holds for any deterministic bounded sequence $r=r_N>0$ such that $N^2T^3r^4\to\infty$, in particular at each fixed distance.
\end{thm}

On the exceptional event of failure of existence through $T$ we may assign arbitrary values to the observables. For instance $T=N^{-1/3}$ allows a particle of speed of order one to travel a distance comparable with a typical nearest neighbor separation.

\begin{cor}\label{indcor}
Suppose that
\[
 \frac1{6\sqrt\pi}<\sigma^2<\frac4{9\sqrt{3\pi}} .
\]
There is a unique $r_*>0$ with $B(r_*)=\sigma^2$. For any fixed $0<r<r_*<R$, with probability tending to $1$ the mean square radius increases, the number of pairs within $r$ increases and the number of pairs within $R$ decreases between $0$ and $T$.
\end{cor}
\begin{proof}
The quantity $H(r)/r^3$ is proportional to the average of a strictly radially decreasing Gaussian density over a ball. It decreases strictly from the volume of the unit ball times $(12\pi)^{-3/2}$ to zero. Apply Theorem \ref{indmain} to the 2 distances and the mean square radius, taking the intersection of the 3 events.
\end{proof}

For example, take $\sigma^2=0.12$. The 2 endpoints are about $0.0940$ and $0.1448$. Using
\[
 H(r)=\frac{4\pi}{(12\pi)^{3/2}}\int_0^r s^2 e^{-s^2/12}\,ds
\]
gives $r_*\simeq 1.9554$. The table gives the leading change divided by $T^2$ in the fraction of pairs within each distance.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$r$ & $0.5$ & $1$ & $1.5$ & $2$ & $3$ \\
\hline
$B(r)$ & $0.14297$ & $0.13774$ & $0.12952$ & $0.11899$ & $0.09414$ \\
\hline
$r^3D(r)$ & $0.00038$ & $0.00195$ & $0.00258$ & $-0.00042$ & $-0.01038$ \\
\hline
\end{tabular}
\end{center}

The values in the table and $r_*$ are computed by the program constants.py, which also checks the other explicit constants of the paper. In particular the changes of sign concern the counts themselves. Dividing by a growing radius of the cloud could have produced an apparent concentration by a mere change of units. All distances in the table are in the initial units.

To recover physical units for total mass $M$ and initial position standard deviation $R_0$, the units of time and squared velocity are $\sqrt{R_0^3/(GM)}$ and $GM/R_0$. Thus the parameter in the corollary is the variance of one velocity coordinate multiplied by $R_0/(GM)$.

\section{Close encounters}

Sylos Labini \cite{Sylos} studies numerically the relaxation of an initially uniform sphere as the velocity dispersion varies. Our initial density is Gaussian, and the time interval shrinks with $N$. This restriction is important. For fixed time intervals Lazarovici and Pickl \cite{LP} obtain the Vlasov-Poisson dynamics by changing the force below a radius $N^{-1/3+\varepsilon}$. Feistl-Held and Pickl \cite{FP} prove a mean field theorem for either sign of the force, with a modification at distances of order $N^{-5/12+\varepsilon}$. We will keep the exact force by following the closest approaches during a short interval.

We first describe the geometry of the free trajectories. Write
\[
 x_i^0(t)=X_i+tV_i,\quad L=\log N,\quad A=32TL.
\]
For a pair of labels use the notation
\[
 d_{ij}=\min_{0\le t\le T}|x_i^0(t)-x_j^0(t)|,\qquad
 u_{ij}=|V_i-V_j|,\qquad w_{ij}=\max\{u_{ij},d_{ij}/T\}.
\]
The second term in the maximum takes care of 2 particles with very small relative velocity. For a single pair we often omit the indices. We use $C L^p$ for a constant times a fixed power of $L$, allowing the constant and the power to increase from line to line.

\begin{lem}\label{indtube}
Condition on one trajectory, with $|V_i|\le L$, and restrict the other label to $|V_j|\le L$ and $|X_j-X_i|\le 2A$. For $N^{-2}\le s\le C T L^2$, the probability of each of the events
\[
 d\le s,\qquad wd\le s,\qquad w^2d\le s
\]
together with these restrictions is at most $CL^p T s^2$, uniformly in the first trajectory.
\end{lem}
\begin{proof}
Given both velocities, the possible initial positions of the other particle for $d\le b$ lie in a tube of radius $b$ about a segment of length $Tu$. Boundedness of the spatial density gives the bound $C(b^3+Tub^2)$. This proves the first assertion. In integrating over the second velocity we can use the bound $Cu^2\,du$ on $[0,2L]$, since its density is bounded.

For $w^k d\le s$, $k=1,2$, we can take
\[
 b=\min\{(sT^k)^{1/(k+1)},s/u^k\},\qquad u_0=(s/T)^{1/(k+1)} .
\]
Below $u_0$ use the first value $Tu_0$. The integral is at most $CT^3u_0^6$, equal up to a constant to $s^3$ for $k=1$ and $Ts^2$ for $k=2$. Above $u_0$ the 2 integrals are bounded by
\[
 C s^3\int_{u_0}^{2L}u^{2-3k}\,du
 \quad\hbox{and}\quad
 CTs^2\int_{u_0}^{2L}u^{3-2k}\,du
\]
when $u_0<2L$. For $k=2$ the first bound is at most $Cs^3u_0^{-3}=CTs^2$. All remaining factors cost at most powers of $L$, since $s/T\le CL^2$ and $s\ge N^{-2}$.
\end{proof}

A pair can pass very close. The key point is that a third particle is then unlikely to deflect one of the partners appreciably during the passage. Choose constants
\[
 1-\alpha/2<\gamma<\min\{1,3\alpha\},\qquad
 3/2-\alpha<\delta<1+\alpha .
\]
The first interval explains the lower bound $2/7$ in the theorem. It is a limitation of the method, see Proposition \ref{sharp} below.

\begin{lem}\label{indgood}
With probability tending to $1$, all initial positions and velocities have norm at most $L$, and the following bounds hold. For pairs initially within $2A$, and triples of distinct labels with both indicated pairs initially within $2A$, we have respectively
\[
 w_{ij}^2d_{ij}\ge N^{-\gamma},\qquad
 d_{ij}w_{ik}d_{ik}\ge N^{-\delta}.
\]
Uniformly in $i$, the number of $j\ne i$ initially within $b$ is at most $CL^p(1+Nb^3)$ for $A\le b\le 4L$. Among $j$ initially within $2A$ the number with $w_{ij}d_{ij}\le s$ is at most $CL^p(1+NTs^2)$ for $N^{-2}\le s\le 4096TL^2$.
\end{lem}
\begin{proof}
Gaussian tails give the first bound. A union bound and Lemma \ref{indtube} give failure probability at most $CL^p N^{2-\alpha-2\gamma}$ for the pair inequality on the event of bounded velocities. Since $w\le 64L$ for pairs considered here, this inequality implies
\[
 d\ge N^{-\gamma}/(64L)^2,\qquad wd\ge N^{-\gamma}/(64L).
\]
Thus $d$ and $wd$ can both be put in dyadic intervals from $N^{-2}$ to $C T L^2$. Conditional on label $i$, the data for $j$ and $k$ are independent. If the upper ends $s_1,s_2$ of the 2 intervals satisfy $s_1s_2\le 4N^{-\delta}$, the probability for a given triple in these intervals is at most
\[
 CL^p T^2s_1^2s_2^2\le CL^p T^2N^{-2\delta}.
\]
Summing over the intervals and triples costs at most $CL^p N^{3-2\alpha-2\delta}=o(1)$.

For the counting assertions condition again on $i$. Use the bounded spatial density for the first count and Lemma \ref{indtube} for the second, retaining the restriction on the other velocity. A binomial variable of mean $\mu$ exceeds $2\mu+10L$ with probability at most $N^{-5}$, by the exponential moment at $1/2$. Take a union bound over the labels and dyadic endpoints and then enlarge to the next endpoint. The velocity restriction is automatic on the event already obtained.
\end{proof}

Here and below the dyadic intervals can extend to twice the indicated upper endpoint. We will apply the counting bounds to sums of forces. For any subset $J$ of neighbors of $i$ initially within $2A$, we have on this event
\[
 \sum_{k\in J}\frac1{w_{ik}d_{ik}}
 \le CL^p\left(\max_{k\in J}\frac1{w_{ik}d_{ik}}+NT^2\right),
\]
with zero for an empty maximum. Indeed each interval $(s/2,s]$ costs at most $CL^p(1/s+NTs)$. Sum from the smallest occupied interval to $CT L^2$. Similarly the initial shells outside $A$ give
\[
 \frac1N\sum_{|X_i-X_k|>A}|X_i-X_k|^{-m}
 \le CL^p\left(1+\frac1{NA^m}\right),\qquad m=2,3.
\]
These estimates allow many neighbors. No minimum deterministic spacing has been imposed.

\begin{prop}\label{indpaths}
For the independent experiment, on the event of Lemma \ref{indgood} and for large $N$ we have collision-free motion through $T$, with
\[
 \max_i\sup_{t\le T}|x_i'(t)-V_i|=o(1),\qquad
 \max_{i\ne j}\sup_{t\le T}
 \frac{|x_i(t)-x_j(t)-x_i^0(t)+x_j^0(t)|}{|x_i^0(t)-x_j^0(t)|}=o(1)
\]
where the times range from $0$ to $T$.
\end{prop}
\begin{proof}
For continuation assume first that all speeds are at most $2L$ and all separations are at least half the corresponding free separations. We will improve both bounds. If $\tau$ minimizes the free separation of a pair on $[0,T]$, then
\[
 |x_i^0(s)-x_j^0(s)|^2\ge d^2+u^2(s-\tau)^2 .
\]
This follows by projection onto a segment, also when the nearest point is an endpoint. In particular
\[
 \int_0^t\frac{ds}{|x_i^0(s)-x_j^0(s)|^2}\le\frac{C}{wd}.
\]
For $w=u$ integrate over the whole line. For $w=d/T$ use $T/d^2$. For pairs initially within $2A$ we also have
\[
 \int_0^t\frac{(t-s)\,ds}{|x_i^0(s)-x_j^0(s)|^2}
 \le \frac{CL}{w^2d}\,|x_i^0(t)-x_j^0(t)|.
\]
For $u\ge d/T$ use $t-s\le |s-\tau|+(t-\tau)_+$. The first integral costs at most $C\log(1+u^2T^2/d^2)/u^2$, and the second at most $C(t-\tau)_+/(ud)$. Now use the pair bound on $d$ and divide by the final free separation. For $u<d/T$ the bound follows from $T^2/d^2$.

Consider the change of velocity of particle $i$. The neighbors initially within $A$ contribute at most
\[
 \frac C N\sum_{k:\,0<|X_i-X_k|\le A}\frac1{w_{ik}d_{ik}}
 \le CL^p (N^{\gamma-1}+T^2).
\]
For all other neighbors the actual separation stays comparable with the initial one by the speed bound. Their total contribution is at most $CL^p T(1+1/(NA^2))$. Both bounds tend to zero. This improves the velocity bound, and gives $x_i(t)-x_i^0(t)=o(T)$ uniformly. For pairs initially farther apart than $A$ this already gives the relative estimate.

Fix a pair $i,j$ initially within $A$. In the twice integrated equation for their difference, consider 3 contributions. Divide each by $|x_i^0(t)-x_j^0(t)|$. Their mutual force contributes at most
\[
 \frac{CL}{N w_{ij}^2d_{ij}}\le CLN^{\gamma-1}
\]
by the weighted integral above. For third particles initially within $A$ of at least one endpoint, the initial distances from both are at most $2A$. For example, their contribution through $i$ after division is at most
\[
 \frac{CT}{Nd_{ij}}\sum_{k\in J}\frac1{w_{ik}d_{ik}}
 \le CL^p\big(TN^{\delta-1}+T^3 N^\gamma\big),
\]
where $J$ omits both partners. Here we used the triple inequality on the maximum in the sum and the pair inequality on its remaining part. The same proof applies through $j$.

For the remaining particles we must subtract the 2 forces before estimating. The elementary inequality
\[
 |K(y)-K(z)|\le C|y-z|\big(|y|^{-3}+|z|^{-3}\big)
\]
follows by using the derivative when $|y-z|$ is smaller than half the shorter length, and the triangle inequality otherwise. Since $|x_i(s)-x_j(s)|\le A+4TL$, the shell estimate with $m=3$ gives a relative contribution at most
\[
 CL^p\, T^2 A\left(1+\frac1{NA^3}\right)N^\gamma
 \le CL^p(T^3+1/N)N^\gamma .
\]
All 3 bounds tend to zero by the choice of $\gamma,\delta$. The continuation assumptions hold strictly at zero and the improved estimates preclude a first failure. Positive minimum free separation for this finite sample and the velocity bound also preclude a singular endpoint. This proves the proposition.
\end{proof}

\subsection*{Why the exponent 2/7?}

The constraint $\alpha>2/7$ comes from the pair inequality of Lemma \ref{indgood}, through the term $T^3N^\gamma$ in the proof of Proposition \ref{indpaths}. This term reflects a real effect. For a pair passing at distance $d$, the tidal field bends the relative motion by an amount of order $T^3$ during the time interval, and this has to be small compared with $d$. Write $F$ for the mean force of the Gaussian cloud, so that $F(x)=-xM(|x|)/|x|^3$ with $M(r)$ the mass within distance $r$, and consider the positions
\[
 Y_i(t)=X_i+tV_i+\tfrac12t^2F(X_i),
\]
which are used as comparison positions in Section 6. The tidal tensor $DF$ has eigenvalues $-M(r)/r^3$ and $-4\pi\rho(r)+2M(r)/r^3$ at radius $r$. The program tidal.py checks that both are at most $-\lambda_0$, with $\lambda_0=0.210$, for $r\le1/2$. At the origin $DF=-(4\pi/3)\rho(0)I_3$.

\begin{prop}\label{sharp}
For the independent Gaussian data and $T=N^{-\alpha}$ with $0<\alpha<2/7$, the following happens with probability tending to $1$. There are labels $i\ne j$ initially within $2A$, and a time $0<t\le T$, such that
\[
 |Y_i(t)-Y_j(t)-x_i^0(t)+x_j^0(t)|\ge|x_i^0(t)-x_j^0(t)| .
\]
That is, the mean field alone moves the pair by more than its free separation.
\end{prop}

\begin{proof}
Put $Z=X_i-X_j$, $m=(X_i+X_j)/2$ and $U=V_i-V_j$. These are independent. The free relative motion $Z+sU$ reaches its closest approach at $\tau=-Z\cdot U/|U|^2$, at distance $d$. Put $c_0=\lambda_0/64$ and count the pairs with
\[
 |m|\le1/2,\qquad 1\le|U|\le2,\qquad T/2<\tau<T,\qquad d\le c_0T^3 .
\]
For such a pair $T/4\le|Z|\le3T$, so the pair is initially within $2A$. Expanding $F$ about $m$, the even terms cancel and $F(X_i)-F(X_j)=DF(m)Z+O(|Z|^3)$. At $t=\tau$ the free separation is $d$, while
\[
 |Y_i(\tau)-Y_j(\tau)-x_i^0(\tau)+x_j^0(\tau)|=\tfrac12\tau^2|F(X_i)-F(X_j)|\ge\frac{T^2}8\left(\frac{\lambda_0T}4-CT^3\right)\ge c_0T^3
\]
for large $N$. It remains to show that some pair is counted.

Conditional on $U=u$, the vector $Z$ must lie in a cylinder of radius $c_0T^3$ along $-u$, at distances from $T|u|/2$ to $T|u|$ from the origin. There its density is at least $q(0)/2$ for large $N$, and the cylinder has volume $\pi c_0^2T^7|u|/2$. Since $m$ is independent of $Z$ and $U$, the expected number of counted pairs is at least $cN^2T^7$, which tends to infinity since $\alpha<2/7$. Conditional on the data of one label, the probability that another one makes a counted pair with it is at most $CT^7$, by the bounded densities. Pairs without a common label are independent. Thus the variance is at most the mean plus $CN^3T^{14}$, which is small compared with the square of the mean. Chebyshev's inequality finishes the proof.
\end{proof}

Thus for $\alpha<2/7$ some close pairs must be compared with their own bent relative paths, not with free lines. We expect these pairs to be harmless, since they form a fraction of order $T^4$ of the pairs initially within $2A$. The triple inequality of Lemma \ref{indgood} gives the weaker constraint $\alpha>1/4$, with a third particle in place of the mean field.

Here is what a proof for smaller $\alpha$ has to provide.
\begin{enumerate}
\item A reference path for each close pair, solving $z''=\Theta(s)z$, where $\Theta(s)$ is the tidal tensor acting on the pair. Its smooth part is $DF$. The nearest neighbors, at distances of order $N^{-1/3}$, contribute a fluctuating part of order one as well: this is the tidal analogue of the Holtsmark fluctuations of the force, see Chandrasekhar \cite{Chandra}.

\item A bound on the law of the true distance of closest approach, in place of the explicit free formula of Lemma \ref{indtube}. The volume preservation in phase space used in the proof of Lemma \ref{coldpaths} is a natural tool here.

\item Existence. By the theorem of von Zeipel, in the form of McGehee \cite{McG}, a singularity with bounded positions is a collision. Collisions form a null set \cite{FK,Saari}. So this part reduces to showing that, with probability tending to one, the positions stay bounded as long as the solution exists on $[0,T]$.
\end{enumerate}

It would be interesting to know whether Theorems \ref{indmain} and \ref{indcontrol} hold for all $0<\alpha<1/2$. A positive answer with uniform control as $\alpha\to0$ would bring the fixed time question of Section 8 within reach.

\subsection*{The closest approach}

In the first experiment we took a photograph and looked for the 2 closest particles. What do we see if we let the camera run? Even for free motion the answer changes. The ball used to count neighbors sweeps out a tube.

\begin{thm}\label{flyby}
For the exact Gaussian Newtonian experiment, $T=N^{-\alpha}$ with $2/7<\alpha<1/2$ and $a>0$, put
\[
 D_{ij}(I)=\min_{t/T\in I}|x_i(t)-x_j(t)|,\qquad
 H_N(I,a)=\#\{i<j:N\sqrt T D_{ij}(I)\le a\}
\]
for a closed subinterval $I$ of $[0,1]$. For any finite family of intervals with disjoint interiors the counts converge jointly to independent Poisson variables of respective means $\sigma |I|a^2/(4\pi)$. In particular
\[
 P\left(N\sqrt T\min_{i<j} D_{ij}([0,1])>a\right)
 \longrightarrow \exp\left(-\frac{\sigma a^2}{4\pi}\right)
\]
for the closest approach during the whole experiment.
\end{thm}
\begin{proof}
Begin with the free trajectories. Given $U=V_i-V_j$, the initial difference must belong to the tube of radius $r=a/(N\sqrt T)$ about the segment $-T I U$. The tube has volume
\[
 \pi r^2 T |I|\,|U|+4\pi r^3/3 .
\]
The density of the initial difference is $q(z)=(4\pi)^{-3/2}e^{-|z|^2/4}$. Since $r/T\to0$, multiplying the one-pair probability by $N^2$ gives the limit
\[
 \pi a^2 |I|q(0) E(|U|)=\frac{\sigma a^2}{2\pi}|I| ,
\]
using $E(|U|)=4\sigma/\sqrt\pi$ and dominated convergence. The factor $1/2$ for unordered pairs gives the stated mean.

For one interval use the factorial moments of Lemma \ref{rare}, conditioning first on all velocities. Integrating a position at a leaf of a spanning tree costs at most
\[
 C_a N^{-2}(1+|V_i|+|V_j|).
\]
The products of the speed factors have bounded expectations at any fixed order. Thus a graph on $l$ vertices with $k$ components costs $O(N^{2k-l})$ including the choice of labels. Only disjoint edges remain in the limit.

For several intervals, a free pair counted in 2 of them must be within $r$ at the right endpoint of the earlier interval, by convexity of the distance. The expected number of such pairs is $O(N^2r^3)=o(1)$. Assign each pair to the first interval in which it qualifies. This changes none of the limiting means and makes repeated edges impossible in mixed factorial moments. The same tree argument gives the independent Poisson laws.

On the event of Proposition \ref{indpaths}, for every fixed $0<\delta<1$ and all large $N$, the true counts lie between the free counts at $a/(1+\delta)$ and $a/(1-\delta)$, simultaneously for all the intervals. The limiting expected difference of these bounds tends to zero with $\delta$. This proves the joint assertion, and the final formula follows by taking the probability of zero.
\end{proof}

For $T=N^{-1/3}$ the closest pair in the initial photograph has separation of order $N^{-2/3}$. The closest approach in the film has separation of order $N^{-5/6}$. The latter law is the same with or without gravity. We shall see the effect of gravity by counting many pairs farther apart.

\section{Independent comparison positions}

The uniform estimate above is useful for excluding collisions. For counting close pairs we need a much smaller error on average. Write $\rho$ for the standard Gaussian density in dimension $3$, and put
\[
 F(x)=\int K(x-y)\rho(y)\,dy,\qquad
 Y_i(t)=X_i+tV_i+\tfrac12t^2F(X_i).
\]
For each $t$ the $Y_i(t)$ are independent. The field $F$ is smooth with bounded derivatives of every order, by putting the derivatives on the Gaussian and splitting the kernel at distance one.

\begin{lem}\label{indaverage}
On the event of Lemma \ref{indgood}, for $0\le t\le T$, the errors satisfy
\[
 |x_i(t)-Y_i(t)|\le Ct^2 M_i,\qquad
 E(M_i)\le C\big(N^{-1/3}+TL^2\big)
\]
for variables $M_i$ defined on the whole sample space. We may choose versions $M_i^{(j)}$ independent of $(X_j,V_j)$ with the same expectation bound, for which
\[
 M_i\le M_i^{(j)}+\frac{C}{N|X_i-X_j|^2}
\]
whenever the initial distance is greater than $A$.
\end{lem}
\begin{proof}
Set $b_{ik}=|X_i-X_k|$ and take
\[
 M_i=
 \left|\frac1N\sum_{k\ne i}K(X_i-X_k)-F(X_i)\right|
 +\frac1N\sum_{k\ne i} W_{ik},\qquad
 W_{ik}=\begin{cases}
 TL/b_{ik}^3 & b_{ik}> A,\\
 \max\{d_{ik},N^{-1}\}^{-2}& b_{ik}\le A .
 \end{cases}
\]
The bound $N^{-1}$ is used solely to define an integrable random upper estimate. On the good event every near pair has $d_{ik}>N^{-1}$ for large $N$. By Proposition \ref{indpaths}, the change of each near force kernel is bounded by $CW_{ik}$, and for far forces the derivative bound gives the same conclusion. Integrating twice gives the position estimate. Omit the $j$ terms in both sums to obtain $M_i^{(j)}$, leaving $F$ and $N$ unchanged.

For the first absolute value, condition on $X_i$ and split the kernel at $b=N^{-1/3}$. Its part inside $b$ has conditional first absolute moment at most $Cb$. The part outside $b$ has second moment at most $C/b$. Conditional independence bounds the mean absolute deviation of the average by $C(b+(Nb)^{-1/2})$. The omission of at most 2 terms in centering costs $O(1/N)$. The scale $N^{-1/3}$ is that of the Holtsmark fluctuations of the force, see Chandrasekhar \cite{Chandra}.

For $b_{ik}>A$, radial integration up to one and the trivial bound beyond one give $E(W_{ik}{\bf1}_{\{b_{ik}>A\}})\le CTL^2$. For the other part, the unconditional tube bound is $P(d_{ik}\le s)\le C(s^3+Ts^2)$ since $E(u_{ik})<\infty$. Sum over dyadic distances from $N^{-1}$ to $A$, including everything below $N^{-1}$ in the first interval. The bound is $C(A+TL)$. This proves both estimates.
\end{proof}

We pass to the count itself. In the next result let $r=r_N$ be deterministic and bounded above. In the comparison argument we only need
\[
 (T+N^{-1/3})L^3=o(r).
\]
Let $C_N^Y$ denote the same fraction of pairs computed from the $Y_i$.

\begin{prop}\label{indtransfer}
For every such sequence of distances and any deterministic $0\le t\le T$, we have
\[
 C_N(t,r)-C_N^Y(t,r)=o_P(T^2r^3).
\]
The assertion also holds jointly at any fixed finite number of these times and distances.
\end{prop}
\begin{proof}
On the good event the maximum displacement from $X_i$ is $O(TL)$ for both systems. A pair counted in only one system must therefore have $r/2<b_{ij}<2r$. In particular $b_{ij}>A$. Charge the pair to the endpoint with the larger error. If this is $i$, the comparison distance must satisfy
\[
 \big|\,|Y_i(t)-Y_j(t)|-r\,\big|\le
 \min\left\{r/2,CT^2\left(M_i^{(j)}+\frac1{Nr^2}\right)\right\}.
\]
Indeed the discrepancy of the 2 distances is at most twice the larger error, and is uniformly $o(r)$.

Now forget the good event and bound the probability of the displayed inclusion alone. Conditional on all data other than those of $j$, the center $Y_i(t)$ and the width are fixed. The law of $Y_j(t)$ has uniformly bounded density. In fact $x\to x+t^2F(x)/2$ is a perturbation of the identity with Lipschitz error less than $1/2$, and convolution with the velocity law preserves a density bound. A spherical shell of half-width $b\le r/2$ has volume at most $Cr^2 b$. Thus the expected fraction of discrepancies on the good event is at most
\[
 CT^2 r^2\left(N^{-1/3}+TL^2+\frac1{Nr^2}\right)=o(T^2r^3).
\]
We have counted both possible endpoints. Markov's inequality and the probability of the good event finish the proof. Deleting the other endpoint in Lemma \ref{indaverage} is essential for the conditioning.
\end{proof}

\section{The change in the pair count}

We can now do a calculation involving just 3 independent particles. The first 2 make the pair being counted. The third generates the mean attraction.

\begin{lem}\label{indflux}
For $2$ independent comparison positions and bounded $r>0$ we have, uniformly as $t\to0$,
\[
 P(|Y_1(t)-Y_2(t)|\le r)-P(|X_1-X_2|\le r)
 =t^2 r^3 D(r)+O(t^4r^3),
\]
where $D(r)=e^{-r^2/4}(8H(r)/r^3-\sigma^2)/(4\sqrt\pi)$ and $H$ is the distribution function of $|\sqrt6 Z|$.
\end{lem}
\begin{proof}
Put $D_0=X_1-X_2$, with density $q(z)=(4\pi)^{-3/2}e^{-|z|^2/4}$, and write
\[
 b(z)=E\big(F(X_1)-F(X_2)\mid D_0=z\big).
\]
The density of the new difference is
\[
 q+\frac{t^2}{2}\big(2\sigma^2\Delta q-div(qb)\big)+O(t^4)
\]
in supremum norm. To justify this expansion, first set $s=t^2/2$ and transport $\rho$ by $x\to x+sF(x)$. The density is $\rho-sdiv(\rho F)+O(s^2)$ in both integral and supremum norm. Indeed differentiate the inverse change of variables twice in $s$. The inverse derivatives are bounded, the displacement is bounded and the Gaussian derivatives have integrable Gaussian majorants with a slightly smaller exponent. Convolution of 2 such densities, reflecting the second, gives the difference law. Its linear coefficient is $-div(qb)$, as is also seen by differentiating a smooth test function. Finally the independent velocity difference adds a centered Gaussian of covariance $2\sigma^2t^2I_3$. Taylor expansion through degree 3 on $q$ and degree one on the linear coefficient gives the claimed remainder, using the bounded spatial derivatives of the convolutions.

To evaluate $b$, let $X_3$ be an independent standard Gaussian. Then
\[
 W=(X_1+X_2)/2-X_3
\]
is independent of $D_0$ with covariance $3I_3/2$. By oddness of $K$ and symmetry of $W$,
\[
 b(z)=2E(K(z/2+W))=-\frac{8z}{|z|^3}P(2|W|\le |z|)
      =-B(|z|)z .
\]
For the middle equality, if $f$ is a smooth radial probability density, then
\[
 (K*f)(z)=-\frac z{|z|^3}\int_{|y|\le |z|}f(y)\,dy .
\]
Indeed rotation invariance makes the field radial. Its flux through the sphere of radius $|z|$ is $-4\pi$ times the enclosed mass, since $K$ has divergence zero off the origin and flux $-4\pi$ about it. Apply this to the density of $W$ at $z/2$. This explains the variance $6$ of $2W$ and the factor $8$. Integrate the density over the ball of radius $r$. Since $2\nabla q(z)=-zq(z)$, the boundary flux divided by $2$ is
\[
 2\pi r^3 q(r)\big(B(r)-\sigma^2\big)=r^3D(r),
\]
where $q(r)$ denotes the radial value. The error is bounded by the volume times $O(t^4)$.
\end{proof}

The term involving $\sigma^2$ is exactly what free motion would give. To see the other term in a single realization we must compare its size with the fluctuations produced by counting.

\begin{lem}\label{indvar}
At the comparison positions, for $0\le t\le T$ and bounded distances with $T=o(r)$,
\[
 Var\big(\Delta C_N^Y(t,r)\big)
 \le C\left(\frac{T^2r^6}{N}+\frac{Tr^2}{N^2}\right).
\]
Here the $2$ counts in the difference use the same initial sample.
\end{lem}
\begin{proof}
Write $\xi_i=(X_i,V_i)$ and let $h(\xi_i,\xi_j)$ be the difference of the 2 indicators. Recall the decomposition of Hoeffding \cite{Hoeff}
\[
 h(\xi_i,\xi_j)=\mu+h_1(\xi_i)+h_1(\xi_j)+h_2(\xi_i,\xi_j),
 \quad \mu=E(h),\quad h_1(\xi_i)=E(h\mid\xi_i)-\mu .
\]
The last term has conditional mean zero given either endpoint. Thus its contributions on different unordered pairs are uncorrelated, even if an endpoint is shared. The variance of the average is
\[
 \frac4N E(h_1^2)+\frac{1}{\binom N2}E(h_2^2).
\]
For the first term integrate the one-particle densities over balls of radius $r$ about $Y_i(t)$ and $X_i$. Their difference in supremum norm is $O(T^2)$ by the preceding change of variables and Gaussian convolution. Translating the ball costs at most $Cr^3T(1+|V_i|)$ by the bounded gradient of $\rho$. This gives $E(h_1^2)\le CT^2r^6$.

For the other term use $E(h_2^2)\le E(h^2)$. Given both velocities, a change requires an initial separation in a shell about $r$ of half-width $b=CT(1+|V_i|+|V_j|)$. Its volume is at most $C(r^2b+b^3)$, including when $b>r$. Integrate over the velocities to conclude.
\end{proof}

We give the proof of the first theorem before looking at the case in which the 2 terms in the change, the signal and the random error, are comparable.

\begin{proof}[Proof of Theorem \ref{indmain}]
Set $r_c=(N^2T^3)^{-1/4}$. Its exponent in $N^{-1}$ is $(2-3\alpha)/4$, strictly smaller than both $\alpha$ and $1/3$. Thus $r/r_c\to\infty$ allows the comparison in Proposition \ref{indtransfer}. After division by $T^4r^6$ the variance bound is
\[
 C\left(\frac1{NT^2}+\frac1{N^2T^3r^4}\right)=o(1).
\]
Apply Lemma \ref{indflux} and Chebyshev's inequality. This proves the assertion about the pairs.

For the radius, replacing $x_i(T)$ by $Y_i(T)$ costs $o_P(T^2)$ even after centering, by Lemma \ref{indaverage} and the $O(L)$ bound on the positions on the good event. Use
\[
 |Y_i(T)|^2-|X_i|^2
 =2T X_i\cdot V_i+T^2\big(|V_i|^2+X_i\cdot F(X_i)\big)
 +T^3 V_i\cdot F(X_i)+T^4|F(X_i)|^2/4 .
\]
The average of the first term is $O_P(T/\sqrt N)=o_P(T^2)$. The same expansion for the sample means contributes $o_P(T^2)$ by centering and independence. For the quadratic term use the law of large numbers and
\[
 E(X_1\cdot F(X_1))=\tfrac12 E(D_0\cdot K(D_0))
 =-\tfrac12 E(1/|D_0|)=-\frac1{2\sqrt\pi}.
\]
The last value follows by integrating the density $q$ in spherical coordinates. The remaining terms are $o_P(T^2)$. Existence was proved in Proposition \ref{indpaths}.
\end{proof}

In particular, at $T=N^{-1/3}$ the result just proved and Corollary \ref{indcor} give Theorem B. Notice that independent initial and final samples would give a much larger error. For fixed $r>0$ the first projection of the initial indicator is the centered version of
\[
 x\to \int_{|x-y|\le r}\rho(y)\,dy .
\]
This is a nonconstant function of a Gaussian point. Its contribution to the variance of the fraction has order $1/N$. When we reuse the same particles the variance of the difference from this part has order at most $T^2/N$.

\subsection*{At the separating distance}

Precisely at the distance separating an increase from a decrease, the leading term vanishes. How accurately could we locate that distance by counting pairs? Put
\[
 f(r)=r^3 D(r),\qquad G_r(x)=\int_{|z|\le r}\rho(x+z)\,dz ,
\]
where $\rho$ is the standard Gaussian density.

\begin{thm}\label{window}
In the experiment of Theorem \ref{indmain} fix $r>0$ and take $r_N=r+b/(\sqrt N T)$ for $b\in\mathbb R$. Jointly for any finite list of $b$ and $0\le s\le1$ we have
\[
 \frac{\sqrt N}T\big(\Delta C_N(sT,r_N)-s^2T^2 f(r)\big)
 \ \longrightarrow\ sZ_r+b s^2 f'(r)
\]
in law, with the same centered Gaussian $Z_r$ of variance $4\sigma^2 E(|\nabla G_r(X_1)|^2)>0$ throughout the list.
\end{thm}
\begin{proof}
The quantitative discrepancy bound in the proof of Proposition \ref{indtransfer} gives an error tending to zero in probability, since
\[
 \sqrt N T(N^{-1/3}+TL^2+N^{-1})=o(1).
\]
For the comparison positions Lemma \ref{indflux} gives the stated deterministic term by Taylor expansion and $\sqrt N T^3\to0$. In the proof of Lemma \ref{indvar} the term with kernel $h_2$ has variance $O(1/(NT))$ after normalization. For the other term we have
\[
 T^{-1}h_1(X_i,V_i)\longrightarrow sV_i\cdot\nabla G_r(X_i)
 \quad\text{in }L^2 .
\]
Indeed the change in density costs $O(T^2)$ before division, and Taylor expansion of $G_{r_N}$ at $X_i$ has remainder bounded by $CT^2(1+|V_i|^2)$. The gradients converge uniformly as $r_N\to r$. Both sides are centered, so the error after summation with multiplier $2/\sqrt N$ tends to zero in $L^2$. The ordinary central limit theorem now applies to the same sum for all entries of the list. The variance is positive because $G_r$ is smooth and nonconstant.
\end{proof}

At $r=r_*$ in Corollary \ref{indcor} we have $f(r_*)=0$ and $f'(r_*)<0$ by strict radial decrease of the Gaussian density defining $B$. The probability of an increase at time $T$ tends to $P(Z_{r_*}>-bf'(r_*))$. It is $1/2$ at the separating distance itself. For nearby radii the same random variable decides all the signs in a finite list.

\section{Running the same experiment twice}

There is an alternative way of isolating the effect of gravity. Starting with precisely the same $X_i,V_i$, run one cloud with gravity and one with no forces. Write $C_N^0(t,r)$ for the fraction within $r$ in the second cloud. Much of the random error now cancels.

\begin{thm}\label{indcontrol}
For $T=N^{-\alpha}$ with $2/7<\alpha<1/2$, let $r>0$ be bounded above with $(T+N^{-1/3})(\log N)^3=o(r)$ and $NT r^2\to\infty$. Then
\[
 \frac{C_N(T,r)-C_N^0(T,r)}{T^2r^3}
 -\frac{e^{-r^2/4}}{4\sqrt\pi}B(r)\ \longrightarrow\ 0
\]
in probability. In particular at any fixed distance the cloud with gravity has more close pairs with probability tending to $1$, for every fixed $\sigma>0$.
\end{thm}
\begin{proof}
Use Proposition \ref{indtransfer} and compare $Y_i(T)$ with $x_i^0(T)$. The expectations follow from Lemma \ref{indflux}, putting $F=0$ for the free experiment. The 2 positions differ by at most $CT^2$ for every label. A changed pair must therefore be in a shell of width $CT^2$ for the free positions. Conditional on either label, the probability of this is bounded by $CT^2r^2$ by the bounded free density. The variance decomposition just proved gives a bound
\[
 C\left(\frac{T^4r^4}{N}+\frac{T^2r^2}{N^2}\right).
\]
After division by $T^4r^6$ both terms tend to zero.
\end{proof}

The program flux.py checks the coefficients of Lemma \ref{indflux} and of Theorem \ref{indcontrol} by Monte Carlo, with independent comparison positions. At $t=0.3$, $r=1$ and $\sigma^2=0.12$, with $2\cdot10^7$ pairs, it finds $0.0150$ for the normalized excess over free motion, against $0.0151$ predicted. For the change itself it finds $0.0021\pm0.0005$, against $0.00195$. The same samples estimate the excess much more accurately than the change, which is the point of the comparison.

For instance, take $T=N^{-1/3}$ and $r=N^{-3/10}$. We will see that the sign of the change in the original cloud is then asymptotically a fair coin. Nevertheless the excess over the companion cloud has a definite positive sign with probability tending to one. The coupling by the same initial data is part of the assertion.

\subsection*{A fixed observation time}

What if the observation time stays fixed as $N$ increases? First do the experiment with a continuous cloud. Take a single random point $(Q_0,V_0)$ with the Gaussian law of $(X_1,V_1)$ and solve the attractive Vlasov-Poisson equations in the form
\[
 \dot Q_s=V_s,\qquad \dot V_s=F_s(Q_s),\qquad F_s=K*\rho_s ,
\]
where $\rho_s$ is the density of $Q_s$. With a tilde denoting an independent copy, put
\[
 p_t(r)=P(|Q_t-\widetilde Q_t|\le r),\qquad
 p_t^0(r)=P(|Q_0+tV_0-\widetilde Q_0-t\widetilde V_0|\le r).
\]
Here we can choose the same time interval for all distances, however large.

\begin{thm}\label{vporder}
For the Gaussian Vlasov-Poisson flow above, for each $\sigma>0$ there is $t_0>0$ such that $p_t(r)>p_t^0(r)$ for every $0<t\le t_0$ and every $r>0$. Moreover
\[
 \frac{p_t(r)-p_t^0(r)}{t^2r^3}
 =\frac{e^{-r^2/4}}{4\sqrt\pi}B(r)+o(1)
\]
uniformly on $0<r\le R$ as $t\downarrow0$, for each finite $R$.
\end{thm}
\begin{proof}
Global classical solutions for such data are due to Pfaffelmoser \cite{Pf} and to Lions and Perthame \cite{LPe}. We only need a short time, and we give the details needed below. On $[0,\tau]$ take continuous trial fields $E_s$ commuting with rotations, with supremum norm and spatial Lipschitz constant at most $M$. Transport the initial density $f_0$ by the characteristic equations with field $E$, obtaining $f_s^E$ by composition with the inverse flow. The flow preserves volume by zero divergence, also for Lipschitz fields by smooth approximation. For $\tau(1+M)\le1$ the inverse flow fixes the origin and is bi-Lipschitz with constants at most $e$. Thus $f_s^E$ and its first derivatives in phase space are bounded almost everywhere by $C e^{-c(|x|^2+|v|^2)}$, independently of $M$.

The spatial density $\rho_s^E$ is continuous, radial and uniformly bounded. By the shell formula in Lemma \ref{indflux}, $K*\rho_s^E$ is uniformly bounded and continuously differentiable in space with uniformly bounded derivative. Indeed the enclosed mass divided by the cube of the radius is bounded by $4\pi\|\rho_s^E\|_\infty/3$ and tends to $4\pi\rho_s^E(0)/3$ at zero. For trial fields $E,D$ the inverse flows differ by at most $e\tau\|E-D\|_\infty$, by Gronwall's inequality. The Gaussian derivative bound for $f_0$ therefore bounds the difference of the transported densities by $C\tau\|E-D\|_\infty e^{-c(|x|^2+|v|^2)}$. Integrating and splitting $K$ at radius one gives a contraction in supremum norm for $M$ large and then $\tau$ small. The fixed field gives a classical solution, with phase density $f_s$ satisfying the preceding bounds.

Fix $t$ and switch off gravity at time $s$, where $0\le s\le t$. The final position and its derivative with respect to the switching time are
\[
 W_s=Q_s+(t-s)V_s,\qquad \dot W_s=(t-s)F_s(Q_s).
\]
Write $g(y,v)=f_s(y-(t-s)v,v)$ and $G(y)=\int g(y,v)\,dv$. The probability that $|W_s-\widetilde W_s|\le r$ has derivative
\[
 -(t-s)\int_{|z|=r} J_{s,t}(z)\cdot\frac zr\,dS(z),
\]
where the current is
\[
 J_{s,t}(z)=2\iint F_s(y-(t-s)v)g(y,v)G(y-z)\,dy\,dv .
\]
Indeed differentiate against a smooth test function of the difference. The 2 force terms agree by interchanging the points and reversing their signs. Integration by parts gives the formula for a ball by smooth approximation, since the current is continuously differentiable in $z$. The endpoints $s=0,t$ give $p_t^0(r),p_t(r)$ respectively.

By Lemma \ref{indflux}, $J_{0,0}(z)=-q(z)B(|z|)z$. On compact sets $J_{s,t}\to J_{0,0}$ in $C^1$ uniformly for $s\le t$ as $t\downarrow0$. This follows by differentiating $G(y-z)$ and using the Gaussian bounds, since the inverse flows converge locally in $C^1$ to the identity. All the currents vanish at zero by symmetry, so the error is $o(1)|z|$ on $|z|\le R$. Integration in $s$ gives the stated expansion, since $\int_0^t(t-s)\,ds=t^2/2$. This proves strict positivity on $0<r\le R$ for small $t$.

For the tail, the initial point giving $(W_s,V_s)=(y,v)$ is $(y-tv+O(t^2),v+O(t))$ by bounded acceleration. Thus for any $0<\delta<1/2$ and all sufficiently small $t$,
\[
 g(y,v)\le C e^{-(1-\delta)|y|^2/2-c_\sigma|v|^2}\quad(v\in\mathbb R^3),\qquad
 g(y,v)\ge c e^{-(1+\delta)|y|^2/2}\quad (|v|\le1),
\]
where $c_\sigma>0$ is independent of $\delta$, by completing squares. The same bounds hold for $G$ with the velocity terms omitted. Let $z=rn$ with $|n|=1$. On $|y-z/2|\le r/8$, $|v|\le r$, $t\le1/8$, the point $x=y-(t-s)v$ lies within $r/4$ of $z/2$. Hence $n\cdot F_s(x)\le-c/r^2$ for large $r$ by the shell formula, since the mass in the unit ball stays bounded below. Restricting to $|y-z/2|\le1$, $|v|\le1$ gives a negative contribution to $n\cdot J_{s,t}(z)$ of magnitude at least $cr^{-2}e^{-(1+\delta)r^2/4}$. Outside the larger region the absolute contribution is at most
\[
 C e^{-(1-\delta)r^2/4-c' r^2}
\]
with $c'>0$ independent of $\delta$, by boundedness of the force and $|y|^2+|y-z|^2=r^2/2+2|y-z/2|^2$. Choose $\delta<2c'$ and then $R$ large. The current is strictly inward for $r\ge R$, which completes the proof.
\end{proof}

We can transfer this result to a particle system by changing the force at very small distances. Write $C_N^\beta$ for the pair fraction with force $K^{\beta}_N(z)=-z/\max(|z|,N^{-\beta})^3$.

\begin{cor}\label{vpcut}
For $1/3<\beta<5/12$ and any fixed $0<t\le t_0$, the inequality $C_N^\beta(t,r)>C_N^0(t,r)$ holds simultaneously on any prescribed compact interval in $(0,\infty)$ with probability tending to one.
\end{cor}
\begin{proof}
By Feistl-Held and Pickl \cite[Theorem 2.1]{FP}, with probability tending to one all positions are within $C N^{-1/6}$ of independent copies of $Q_t$ started from the same data. The Gaussian density and its first derivatives satisfy their decay assumptions. For independent copies the pair fractions converge in probability to $p_t$ at each radius, since only pairs sharing a label contribute to the variance, which is $O(1/N)$. Monotonicity and a finite grid give uniform convergence on compact intervals by continuity. Shifting the radius by $\pm2C N^{-1/6}$ sandwiches the particle count, and the same law of large numbers applies to free motion. Apply Theorem \ref{vporder}, since $p_t-p_t^0$ has a positive minimum on the interval.
\end{proof}

This leaves the exact Newtonian force. For the independent Gaussian data, can one prove $C_N(t,r)>C_N^0(t,r)$ with probability tending to one for every sufficiently small fixed $t>0$ and every fixed $r>0$? We call this the fixed time question.

\subsection*{What the fixed time question requires}

The fixed time question involves 2 difficulties of a different nature. The first one is existence. For a fixed number of particles the initial data leading to a collision form a null set \cite{FK,Saari}. However, there are singularities without collision for 5 or more bodies \cite{Xia}. Whether they form a null set is known for 4 bodies \cite{Saari77}, and open in general. Here we only need existence up to $t$ with probability tending to one. The second difficulty is the comparison with the continuous cloud. Here is what suffices.

\begin{prop}\label{reduction}
Fix $0<t\le t_0$, with $t_0$ as in Theorem \ref{vporder}. Suppose that with probability tending to one the solution exists on $[0,t]$, and that the empirical measure $\mu_N=\frac1N\sum_i\delta_{x_i(t)}$ converges weakly in probability to $\rho_t(x)\,dx$. Then for every compact interval $I\subset(0,\infty)$, with probability tending to one, $C_N(t,r)>C_N^0(t,r)$ for all $r\in I$.
\end{prop}

\begin{proof}
The product measure $\mu_N\otimes\mu_N$ converges weakly in probability to $\rho_t\otimes\rho_t$. The set $\{|x-y|\le r\}$ has a boundary of zero limiting mass, since $\rho_t$ is a bounded density. Since the diagonal has weight $1/N$,
\[
 C_N(t,r)=\frac{N\mu_N\otimes\mu_N(|x-y|\le r)-1}{N-1}\longrightarrow p_t(r)
\]
in probability, for each $r$. The free copy consists of independent points of law $Q_0+tV_0$, so $C_N^0(t,r)\to p_t^0(r)$ by the variance bound for pair averages. Both sides are monotone in $r$ with continuous limits, so a finite grid gives uniform convergence on $I$. Finally $p_t-p_t^0$ has a positive minimum on $I$ by Theorem \ref{vporder}.
\end{proof}

The hypothesis follows if all but $o_P(N)$ particles are within any fixed $\eta>0$ of the characteristics of the continuous cloud started from their own data. Such a statement for all particles at once is what one proves with a cutoff \cite{FP,LP}, and what Proposition \ref{indpaths} gives for short times. At a fixed time and with the exact force, a few particles must be allowed to escape. To see this, for a pair of labels write $Z=X_i-X_j$ and $U=V_i-V_j$. The free relative motion $Z+sU$ reaches its closest approach at $s=\tau_{ij}=-Z\cdot U/|U|^2$, with impact parameter $b_{ij}=|Z-\tau_{ij}U|$. Fix $0<\kappa<1/3$ and let $H_N(t)$ be the number of pairs with
\[
 0<\tau_{ij}<t,\qquad |U|\ge N^{-\kappa},\qquad b_{ij}|U|^2\le 2/N .
\]
These are close encounters which happen before time $t$ between particles which are not too slow relative to each other.

\begin{prop}\label{coulomb}
For the independent Gaussian data and fixed $t>0$ we have
\[
 \frac{H_N(t)}{\log N}\longrightarrow\frac{\kappa t}{8\pi\sigma^3}
\]
in probability.
\end{prop}

\begin{proof}
Conditional on $U=u$, the pair is counted when $Z$ lies in a cylinder of length $t|u|$ along $-u$, ending at the origin, of radius $\beta=2/(N|u|^2)\le2N^{2\kappa-1}$. Write $q$ and $q_U$ for the densities of $Z$ and $U$, and $q(s)$ for the radial value. The probability of the cylinder is $\pi\beta^2\int_0^{t|u|}q(s)\,ds\,(1+O(\beta))$, uniformly in $u$, so
\[
 E(H_N(t))=(2\pi+o(1))\int_{|u|\ge N^{-\kappa}}\frac{q_U(u)}{|u|^4}\int_0^{t|u|}q(s)\,ds\,du .
\]
In polar coordinates the integrand is $4\pi q_U(0)q(0)t/|u|+O(1)$ near zero, and it is integrable at infinity. Since $q(0)q_U(0)=(4\pi)^{-3}\sigma^{-3}$ we obtain $E(H_N(t))=\kappa t\log N/(8\pi\sigma^3)+O_t(1)$.

Pairs without a common label are independent. Conditional on the data of one label, the data of another one have bounded density, so the conditional probability of being counted is at most $C\int_{|u|\ge N^{-\kappa}}\beta^2(t|u|+\beta)\,du\le CtN^{-2}\log N$. Thus the pairs sharing a label contribute at most $Ct^2(\log N)^2/N$ to the variance, which is consequently $E(H_N(t))+o(1)$. Chebyshev's inequality finishes the proof.
\end{proof}

The counted pairs are hard encounters. For 2 isolated masses $1/N$ with relative speed $u$ and impact parameter $b$, the relative velocity turns by an angle $\theta$ with $\tan(\theta/2)=2/(Nbu^2)$, see Binney and Tremaine \cite{BT}. The counted pairs thus turn by at least $90$ degrees if they are undisturbed. Their impact parameters are at most $2N^{2\kappa-1}$, far below the typical spacing $N^{-1/3}$, and the encounters last a time of order $b/u\le2N^{3\kappa-1}$. One therefore expects about $\kappa t\log N/(8\pi\sigma^3)$ particles to be deflected by a right angle before time $t$. This is the Coulomb logarithm of stellar dynamics \cite{BT,Chandra}. If so, the maximal distance between the particles and the corresponding characteristics stays of order $t$, and the uniform estimates of \cite{FP,LP} cannot hold without cutoff at a fixed time. A cutoff above $N^{-1/3}$ removes precisely these encounters.

On the other hand the exceptional particles are expected to be of order $\log N$ in number, far fewer than the hypothesis of Proposition \ref{reduction} allows. The growth of small errors is also mild. Goodman, Heggie and Hut \cite{GHH} measured the e-folding time of the exponential instability of $N$-body systems, and found it close to a tenth of a crossing time, with only a double logarithmic dependence on $N$. Over a fixed time this amplifies errors by a factor $(\log N)^{O(1)}$ at most, which is harmless against the polynomial errors of the comparison. The program coulomb.py computes $E(H_N(t))$, and confirms that it differs from $\kappa t\log N/(8\pi\sigma^3)$ by a constant: at $t=0.3$, $\sigma^2=0.12$, $\kappa=1/4$ the difference is about $-0.19$ from $N=10^3$ to $N=10^{12}$, so that $E(H_N(t))$ is still below $1$ at $N=10^6$.

This suggests the following weak form of the mean field limit, for the independent Gaussian data, the exact force and small $t>0$. One would like the solution to exist on $[0,t]$ with probability tending to one, with $\mu_N\to\rho_t(x)\,dx$ weakly in probability. One may even hope that all but $O_P((\log N)^p)$ particles stay within $N^{-c}$ of their characteristics, for some $p,c>0$.

We have tested the fixed time question by direct simulation. The program nbody.c integrates the exact equations, with no modification of the force, by a leapfrog scheme with a common adaptive time step, bounded by $0.02$ times the smallest value over pairs of the separation divided by the relative speed and of the 2-body time $(N|x_i-x_j|^3/2)^{1/2}$. The script runs.sh makes 12 runs with $N=1000$ and with $N=2000$, and 6 runs with $N=4000$, at $\sigma^2=0.12$ and $t=0.3$. The relative energy error stays below $5\cdot10^{-7}$. The program analyze.py compares $(C_N(t,r)-C_N^0(t,r))/(t^2r^3)$ with the small time limit of Theorem \ref{vporder}, and with a Monte Carlo evaluation at $t=0.3$ using the comparison positions of Section 6. Averaged over the runs we find:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$r$ & small time limit & comparison & $N=1000$ & $N=2000$ & $N=4000$\\
\hline
$0.5$ & $0.0189$ & $0.0180$ & $0.0183$ & $0.0193$ & $0.0187$\\
\hline
$1$ & $0.0151$ & $0.0148$ & $0.0146$ & $0.0147$ & $0.0146$\\
\hline
$1.5$ & $0.0104$ & $0.0102$ & $0.0102$ & $0.0103$ & $0.0101$\\
\hline
$2$ & $0.0062$ & $0.0061$ & $0.0061$ & $0.0061$ & $0.0061$\\
\hline
$3$ & $0.0014$ & $0.0014$ & $0.0014$ & $0.0014$ & $0.0014$\\
\hline
\end{tabular}
\end{center}
The standard errors of the run averages are at most $0.0009$ at $r=0.5$ and $0.0004$ at $r=1$, and smaller at larger distances. The excess was positive in each of the $30$ runs at each of the $5$ distances. At these sizes $E(H_N(t))$ is below $1/2$, so the simulations say nothing about the exceptional particles themselves, but they support a positive answer to the fixed time question.

\section{A criterion for other initial densities}

How much of the answer depends on the Gaussian assumption? There is a direct local test. In this section let $\rho$ and $g$ be Schwartz probability densities for the independent positions and velocities. Assume $E(V_i)=0$ and $E(V_iV_i^t)=\sigma^2 I_3$. Write $F=K*\rho$ for the mean force. Let $J$ be a smooth even probability density on $\mathbb R^3$ of compact support and set
\[
 J_b(z)=b^{-3}J(z/b),\qquad
 S_N(t,b)=\frac{1}{\binom N2}\sum_{i<j}J_b(x_i(t)-x_j(t)).
\]
This measures close pairs with a smooth weight. This time the weight has ordinary derivatives along the trajectories. No smoothing enters the force.

\begin{thm}\label{indsmooth}
For the independent data of this section and $T=N^{-\alpha}$, $2/7<\alpha<1/2$, we have
\[
 \lim_{b\downarrow0}\lim_{N\to\infty}
 \frac{S_N(T,b)-S_N(0,b)}{T^2}
 =2\pi\int \rho^3-\sigma^2\int|\nabla\rho|^2
\]
with the inner limit in probability. If the right hand side is positive, then for every sufficiently small fixed $b>0$ the weighted count increases with probability tending to $1$.
\end{thm}
\begin{proof}
For these data replace $L=\log N$ in the trajectory estimates by $N^\eta$, with $\eta>0$ sufficiently small. Here are the details of this change. The probability that the initial maximum exceeds $N^\eta$ tends to zero by the moment bound of any order greater than $2/\eta$. The estimates of tubes use only bounded densities. All dyadic sums still involve $O(\log N)$ terms. The factors $CL^p$ in the probability and continuation estimates use only finitely many fixed powers, independent of $\eta$ for $0<\eta<\alpha/2$. Choose $\gamma,\delta$ first as before. Each power of $N$ required to tend to zero has a strictly negative exponent before the factors $L^p$ are inserted. Thus one can choose a single $\eta$ so all these bounds still tend to zero, including $TL^2$. We also require $\gamma+2\eta<1$, so $d>N^{-1}$ still holds for near pairs. The average error of Lemma \ref{indaverage} uses in addition a finite first moment of speed. Consequently the independent comparison positions still give mean displacement error $o_P(T^2)$. For fixed $b$ the bounded gradient of $J_b$ transfers this estimate to the count.

Put $Z=X_1-X_2$ and $U=V_1-V_2$. In the Taylor expansion of the comparison count, the linear coefficient is the pair average of $\nabla J_b(Z)\cdot U$. It is centered with variance $O_b(1/N)$ by counting shared indices. The quadratic coefficient converges by the same variance estimate to
\[
 \tfrac12 E\big(U^t D^2J_b(Z)U+\nabla J_b(Z)\cdot(F(X_1)-F(X_2))\big).
\]
The mean absolute remainder is $O_b(T^3)$ by boundedness of the force and the third velocity moment. By independence and symmetry the last display equals
\[
 \sigma^2\int\rho\,\Delta(J_b*\rho)+
 \int \rho F\cdot\nabla(J_b*\rho).
\]
Let $b$ decrease to zero. Integration by parts gives $-\int|\nabla\rho|^2$ in the first integral. In the second, use $\rho\nabla\rho=\nabla(\rho^2)/2$ and $divF=-4\pi\rho$, which follows from the flux of $K$ through a sphere.
\end{proof}

For the standard Gaussian, $\int|\nabla\rho|^2=3/(16\pi^{3/2})$ and $\int\rho^3=1/(24\sqrt3\,\pi^3)$. Their ratio with the factor $2\pi$ gives exactly $4/(9\sqrt{3\pi})$, the upper endpoint of Corollary \ref{indcor}. Thus the small distance threshold is stable under the choice of the averaging function. The order of the limits matters in this argument.

\subsection*{Virial equilibrium and the shape of the cloud}

The lower endpoint of Corollary \ref{indcor} comes from the mean square radius. We now compute it for the data of this section and compare it with the threshold of Theorem \ref{indsmooth}. Write
\[
 D(\rho)=\int\!\!\int\frac{\rho(x)\rho(y)}{|x-y|}\,dx\,dy ,
\]
so that $-D(\rho)/2$ is the potential energy of the continuous cloud.

\begin{prop}\label{indvirial}
For the independent data of this section and $T=N^{-\alpha}$, $2/7<\alpha<1/2$, we have
\[
 \frac{I_N(T)-I_N(0)}{T^2}\ \longrightarrow\ 3\sigma^2-\frac{D(\rho)}2
\]
in probability.
\end{prop}

\begin{proof}
The center of mass moves freely, since the internal forces cancel. Thus $|\bar x(T)|^2-|\bar x(0)|^2=2T\bar x(0)\cdot\bar V+T^2|\bar V|^2$ with $\bar V$ the mean velocity, and this is $o_P(T^2)$ since $\bar V=O_P(N^{-1/2})$ and $T\sqrt N\to\infty$. For the average of $|x_i(T)|^2$ follow the proof of Theorem \ref{indmain}, with the changes listed in the proof of Theorem \ref{indsmooth}. On the good event the positions are $O(N^\eta)$, and the comparison error costs $O_P(N^\eta T^2(N^{-1/3}+TN^{2\eta}))=o_P(T^2)$ for small $\eta$. In the expansion of $|Y_i(T)|^2$ the coefficient of $T^2$ has mean
\[
 E|V_1|^2+E\big(X_1\cdot F(X_1)\big)=3\sigma^2+\tfrac12 E\big((X_1-X_2)\cdot K(X_1-X_2)\big)=3\sigma^2-\frac{D(\rho)}2 ,
\]
by antisymmetry of $K$. The other terms are $o_P(T^2)$ as before.
\end{proof}

For the Gaussian we recover $D(\rho)=E(1/|D_0|)=1/\sqrt\pi$. Put $\sigma_v^2=D(\rho)/6$ and $\sigma_c^2=2\pi\int\rho^3/\int|\nabla\rho|^2$. These are the virial value of the velocity variance and the clustering threshold, and their ratio is
\[
 Q(\rho)=\frac{\sigma_c^2}{\sigma_v^2}=\frac{12\pi\int\rho^3}{\int|\nabla\rho|^2\,D(\rho)} .
\]
Thus the clustering threshold lies above the virial value exactly when $Q(\rho)>1$.

\begin{thm}\label{dichotomy}
Take positions and velocities as in this section, the velocities having covariance $\sigma^2I_3$, and $T=N^{-\alpha}$ with $2/7<\alpha<1/2$.
\begin{enumerate}
\item If $Q(\rho)>1$ and $\sigma_v^2<\sigma^2<\sigma_c^2$, then for every sufficiently small fixed $b>0$, with probability tending to $1$, both $I_N$ and $S_N(\cdot,b)$ increase between $0$ and $T$.

\item If $Q(\rho)<1$ and $\sigma^2>\sigma_v^2$, then for every sufficiently small fixed $b>0$, with probability tending to $1$, $I_N$ increases and $S_N(\cdot,b)$ decreases between $0$ and $T$.
\end{enumerate}
\end{thm}

\begin{proof}
Combine Proposition \ref{indvirial} with Theorem \ref{indsmooth}. In the second case $\sigma^2>\sigma_v^2>\sigma_c^2$, so the limit in Theorem \ref{indsmooth} is negative.
\end{proof}

Thus a cloud with velocities independent of positions, launched just above virial equilibrium, gains close pairs at small distances exactly when $Q(\rho)>1$, up to the borderline case. The quantity $Q$ is invariant under translations and under the scaling $\rho\to\lambda^3\rho(\lambda\,\cdot)$, since the 3 integrals scale as $\lambda^6$, $\lambda^5$ and $\lambda$. So it depends only on the shape of the cloud.

\begin{thm}\label{shape}
For the standard Gaussian density $Q=8/(3\sqrt3)$. For every $c>0$ there are Schwartz probability densities $\rho$ with $Q(\rho)<c$, and others with $Q(\rho)>c$.
\end{thm}

\begin{proof}
The Gaussian value follows from the integrals computed above and $D(\rho)=1/\sqrt\pi$.

For small values take $u$ the normalized indicator of the unit ball and $\rho_\delta=u*\varphi_\delta$, with $\varphi_\delta$ the centered Gaussian density of covariance $\delta^2I_3$. This is a Schwartz density with $\int\rho_\delta^3\le\|u\|_\infty^2$. In Fourier variables,
\[
 \int|\nabla\rho_\delta|^2=\int\frac{|\xi|^2|\widehat u(\xi)|^2}{(2\pi)^3}e^{-\delta^2|\xi|^2}\,d\xi,\qquad
 D(\rho_\delta)=\int\frac{4\pi|\widehat u(\xi)|^2}{(2\pi)^3|\xi|^2}e^{-\delta^2|\xi|^2}\,d\xi .
\]
Both increase as $\delta$ decreases. The first tends to infinity by monotone convergence, since $u$ is not in the Sobolev space $H^1$: its distributional gradient is a measure on the unit sphere. The second stays above its positive value at $\delta=1$. Hence $Q(\rho_\delta)\to0$.

For large values let $\varphi$ be the standard Gaussian density, $\varphi_\lambda=\lambda^3\varphi(\lambda\,\cdot)$, and $\rho=(1-\varepsilon)\varphi+\varepsilon\varphi_\lambda$ with $\varepsilon=\lambda^{-1/2}$ and $\lambda\ge1$. Then $\int\rho^3\ge\varepsilon^3\lambda^6\int\varphi^3$. Since $D$ is a positive quadratic form, $D(f+g)\le2D(f)+2D(g)$, and the same holds for $\int|\nabla\cdot|^2$. With the scaling of the 2 functionals this gives
\[
 \int|\nabla\rho|^2\le2(1+\lambda^4)\int|\nabla\varphi|^2,\qquad D(\rho)\le4D(\varphi).
\]
Consequently $Q(\rho)\ge Q(\varphi)\lambda^{9/2}/(8(1+\lambda^4))\ge Q(\varphi)\lambda^{1/2}/16$, which tends to infinity.
\end{proof}

The program profiles.py computes $Q$ for radial profiles. For the densities proportional to $e^{-|x|^{2k}/2}$, with $k=1,2,3,4$, we find
\[
 Q=1.5396,\qquad 1.2606,\qquad 1.0221,\qquad 0.8532 .
\]
So the value $1$ is crossed between $k=3$ and $k=4$, as the top of the cloud flattens. For the core and halo mixtures of the last proof the program finds $Q\simeq1.71$, $2.96$, $5.94$, $12.05$ at $\lambda=4$, $16$, $64$, $256$. The Plummer profile $\rho\propto(1+|x|^2)^{-5/2}$ of \cite{Plummer} is not a Schwartz density, because of its power tail. Formally it gives $Q\simeq1.617$, with $D(\rho)=3\pi/16$.

\section{The fluctuations at small distances}

Return to the single Gaussian cloud with independent initial positions of covariance $I_3$ and velocities of covariance $\sigma^2 I_3$, $\sigma>0$. The scale $r_c=(N^2T^3)^{-1/4}$ appeared from a variance bound. We now show that actual fluctuations occur there. Write $B_0=4/(9\sqrt{3\pi})$ and $D_0^*=(B_0-\sigma^2)/(4\sqrt\pi)$. Write $W_s$ for standard one-dimensional Brownian motion. We use only joint laws at finitely many times.

For a useful special case set $T=N^{-1/3}$. Then $r_c=N^{-1/4}$. This is a scale for detecting a change in the count. It is larger than the typical nearest neighbor separation, and it carries no assertion that a group of that size will stay together.

\begin{thm}\label{indclt}
Take $T=N^{-\alpha}$ with $2/7<\alpha<1/2$ and $r=a r_c$ for fixed $a>0$. For $0\le s\le1$ we have
\[
 \frac{\Delta C_N(sT,r)}{T^2r^3}
 \ \longrightarrow\ s^2D_0^*+\frac1{a^2}\sqrt{\frac{2\sigma}{\pi}}\,W_s
\]
in finite-dimensional distributions. Distinct fixed values of $a$ give independent Brownian motions in the joint limit. If instead $(T+N^{-1/3})(\log N)^3=o(r)$ and $r/r_c\to0$, then
\[
 \frac{N}{r\sqrt T}\Delta C_N(sT,r)
 \ \longrightarrow\ \sqrt{\frac{2\sigma}{\pi}}\,W_s
\]
in the same sense for a single sequence of radii. In this last case the probability of an increase at $s=1$ tends to $1/2$.
\end{thm}

\begin{proof}
We first work in the normalization $N/(r\sqrt T)$, which equals $a^2/(T^2r^3)$ at $r=a r_c$. Write $p=Tr^2$. The comparison error in this normalization tends to zero by Proposition \ref{indtransfer}, since $NT^{3/2}r^2$ is bounded. The expectation of the comparison increment, in this normalization, is
\[
 NT^{3/2}r^2\big(s^2 D(r)+O(T^2)\big)
\]
by Lemma \ref{indflux}. The contribution from the terms depending on just one endpoint has variance bounded by $CNTr^4=O(1/(NT^2))=o(1)$ by Lemma \ref{indvar} and its proof.

Let $h_s$ denote the increment of one comparison indicator up to time $sT$. We first compute the limiting covariance for one pair. Replacing comparison positions by free positions costs $O(T^2r^2)$ in the expectation of the product of 2 increments, by the shell argument of Theorem \ref{indcontrol}. For the free pair let $U=V_1-V_2$ and write $X_1-X_2=(r+Ty)n$ with $|n|=1$ and $y\ge-r/T$. The volume element is $T(r+Ty)^2dy\,dn$. For fixed $n,U$ and almost all $y$ the free increment tends to
\[
 {\bf1}_{\{y+s n\cdot U\le0\}}-{\bf1}_{\{y\le0\}},
\]
since $T/r\to0$. For 2 times $s,v$ the product integrates in $y$ to $\min(s,v)|n\cdot U|$. The increments vanish outside $|y|\le |U|$ and the radial volume factor after division by $Tr^2$ is at most $(1+|U|)^2$ there for large $N$. Dominated convergence gives
\[
 \frac{E(h_s h_v)}p\ \longrightarrow\
 4\pi q(0)\min(s,v)\,\frac{2\sigma}{\sqrt\pi}
 =\frac{\sigma}{\pi}\min(s,v).
\]
Subtracting the means and the projections on single labels has no effect on this limit by the previous bounds. For distinct fixed multiples of $r_c$ the shell centers are separated by a fixed multiple of $r_c$. A free pair cannot cross both distances unless $T|U|$ is at least this large. Gaussian tails and $T/r_c\to0$ at a power rate give zero limiting covariance.

It remains to justify the Gaussian limit, since pairs sharing labels are dependent. Hall \cite{Hall} develops a central limit theorem for degenerate $U$-statistics with varying kernels. Here we give a moment proof for the shells in question. Take any fixed real linear combination of times, and in the first assertion also of finitely many distinct multiples of $r_c$. Absorb the fixed radius ratios into the coefficients, using $r_c$ as the common radius and $p=Tr_c^2$ in that case. Let $k_{ij}$ be this combination of the terms $h_2$ in the decomposition of Lemma \ref{indvar}. These kernels are bounded, centered conditional on either label, and $E(k_{12}^2)/p$ tends to a limit $v_0$ determined by the covariances above.

Consider the $m$-th moment of
\[
 \frac{1}{N\sqrt p}\sum_{i<j}k_{ij}.
\]
Draw an edge for each factor. A vertex occurring only once kills the term by conditional centering. For a surviving graph let $l$ be the number of vertices and $c$ the number of connected components. Then $l\le m$ and $c\le l/2$. For a fixed labeling the absolute expectation is bounded by $C_m p^{l-c}$. Here are details of this estimate. Keep a spanning tree in each component and bound all remaining factors by a constant. Condition on the velocities and integrate the positions successively from the leaves. For an edge $ij$ the shell estimate in Lemma \ref{indvar}, now with one position fixed, gives the bound
\[
 Cp(1+|V_i|+|V_j|)^3
\]
upon integrating the other position. This bound applies also to the subtracted first projections and mean, by integrating the same estimate over unused variables. At the end all remaining velocity moments are bounded independently of $N$.

There are at most $C_m N^l$ labelings. After normalization the bound is
\[
 C_m N^{l-m}p^{l-c-m/2}
 \le C_m(N\sqrt p)^{l-m}.
\]
We have $N\sqrt p\to\infty$ in both regimes. Thus $l<m$ contributes zero in the limit. For $l=m$ we still have a positive power of $p$ unless $c=m/2$. Only disjoint doubled edges remain. If $m=2j$ there are $(2j-1)!!$ pairings of the factors, with asymptotically $N^{2j}/2^j$ assignments of disjoint unordered edges to a given pairing. Their contribution is $(2j-1)!!(v_0/2)^j$ in the limit. The odd moments vanish. These are Gaussian moments, and they determine the law.

Passing from the sum to the fraction of pairs multiplies the normalized variable by $2N/(N-1)$. The covariance is consequently $2\sigma\min(s,v)/\pi$ for a single radius. Joint Gaussianity gives the claimed independence at distinct fixed multiples. Restoring the deterministic term and the indicated normalizations proves the theorem.
\end{proof}

Taking $T=N^{-1/3}$ gives Theorem D. For $r=N^{-3/10}$ we have $r/r_c\to0$, $(T+N^{-1/3})(\log N)^3=o(r)$ and $NTr^2=N^{1/15}$. Thus the second assertion just proved and Theorem \ref{indcontrol} give Theorem C.

\subsection*{A pair of nearby radii}

Independence for distinct multiples of $r_c$ has a qualification. Move a measuring sphere by a distance of order $T$ and the same particles can cross both spheres. For $b,g\in\mathbb R$ write $I_{s,b}(g)$ for the interval with endpoints $b$ and $b-sg$. Here is the idea. Measure the radial position of a pair relative to the sphere of radius $ar_c$ in units of $T$, and let $g$ be its radial relative speed. Until time $sT$ the pair crosses the sphere of radius $r_b$ exactly when its initial position lies in $I_{s,b}(g)$. 2 spheres at distance $|b-c|T$ therefore share crossings when these intervals overlap, and the covariance becomes an expected overlap length rather than zero.

\begin{cor}\label{overlap}
Fix $a>0$ and put $r_b=ar_c+bT$. Jointly for any finite list of $(s,b)\in[0,1]\times\mathbb R$, the variables
\[
 \frac{\Delta C_N(sT,r_b)}{T^2r_b^3}
\]
converge in law to Gaussian variables of means $s^2D_0^*$ and covariance between entries $(s,b)$ and $(v,c)$ given by
\[
 \frac{8\pi q(0)}{a^4}
 E\big(\big|I_{s,b}(G)\cap I_{v,c}(G)\big|\big),\qquad G\sim{\cal N}(0,2\sigma^2),
\]
where the bars denote length. Lists belonging to distinct fixed $a$ are independent in the limit.
\end{cor}
\begin{proof}
Use $X_1-X_2=(ar_c+Ty)n$ throughout the covariance calculation of Theorem \ref{indclt}. With $g=n\cdot U$ the limiting increment is
\[
 {\bf1}_{\{y+sg\le b\}}-{\bf1}_{\{y\le b\}}
 =-sign(g){\bf1}_{I_{s,b}(g)}(y)
\]
almost everywhere in $y$. The 2 signs cancel in a product and the integral is the intersection length. The domination now uses $|y|\le |U|+\max |b|$ over the finite list. All shell bounds and the spanning tree estimate in that proof still apply since $r_b/(ar_c)\to1$. The factor $2$ for the pair fraction and $a^{-2}$ for each normalization give the formula.
\end{proof}

For equal times the overlap is $(s|G|-|b-c|)_+$. Thus the correlation decays on the radial scale $T$. Our proofs use only finitely many photographs.

We have not proved asymptotic equicontinuity in probability in $(s,b)\in[0,1]\times[-B,B]$ for the normalized counts of Corollary \ref{overlap}, with $a>0$ and $0<B<\infty$ fixed. This would give a continuous Gaussian limit in the uniform topology. The comparison estimate in Proposition \ref{indtransfer} controls an error at each prescribed time and radius. A uniform estimate would have to control the many different shells swept out by varying both parameters.

\section{Do the same particles stay together?}

Suppose that on Monday each particle has on average 6 neighbors, and that on Tuesday the answer is again 6. Are they the same 6? Let us keep track of the labels. For the independent Gaussian Newtonian experiment put
\[
 d=N^{-1/3},\qquad \lambda=T/d,\qquad U=V_2-V_1,\qquad b_R=4\pi R^3/3.
\]
Write $K_N(t,Rd)$ for the number of unordered pairs within distance $Rd$ at time $t$. Write $E_N$ for the number passing this test at both $0$ and $T$, and $S_N$ for the number passing it throughout $[0,T]$. We will use the volume of intersection of 2 balls of radius $R$ with centers separated by $w\in\mathbb R^3$,
\[
 A_R(w)=b_R G(|w|/R),\qquad
 G(x)=(1-3x/4+x^3/16){\bf1}_{[0,2]}(x).
\]
Indeed for $|w|\le 2R$ the intersection consists of 2 spherical caps of height $R-|w|/2$. Integrating the cross-sectional areas gives the polynomial above.

\begin{center}
\begin{tikzpicture}[scale=.90]
\foreach \p/\u/\f in {0/0.4/0.704,5/1/0.3125,10/1.6/0.056}{
\begin{scope}[xshift=\p cm]
\begin{scope}
\clip (-\u/2,0) circle (1);
\fill[teal!38] (\u/2,0) circle (1);
\end{scope}
\draw[blue!55!black,thick] (-\u/2,0) circle (1);
\draw[magenta!75!black,thick] (\u/2,0) circle (1);
\draw[thin] (-\u/2,0) to (\u/2,0);
\fill (-\u/2,0) circle (.04) (\u/2,0) circle (.04);
\node at (0,-1.36) {$G(\u)=\f$};
\end{scope}}
\end{tikzpicture}
\end{center}
The pictures show the 2 balls and their intersection for $|w|/R=0.4$, $1$ and $1.6$, with the corresponding values of $G$.

\begin{thm}\label{retain}
Take $R,\sigma>0$ and $T=N^{-\alpha}$ with $2/7<\alpha<1/2$. With $q(0)=(4\pi)^{-3/2}$ we have
\[
 K_N(0,Rd)\sim K_N(T,Rd)\sim \frac N2 q(0)b_R,\qquad
 S_N\sim E_N\sim\frac N2 q(0) E\big(A_R(\lambda U)\big),
\]
where the ratios tend to one in probability. In particular
\[
 \frac{S_N}{K_N(0,Rd)}\sim
 \begin{cases}
 1 & \alpha>1/3,\\
 E\big(G(|U|/R)\big)&\alpha=1/3,\\
 b_R(4\pi\sigma^2)^{-3/2}N^{3\alpha-1}&\alpha<1/3
 \end{cases}
\]
in the same sense.
\end{thm}
\begin{proof}
Begin with free motion. The distance is convex in time, so testing both endpoints suffices. Write $X_2-X_1=dz$. Conditional on $U$, the 2 conditions are $|z|\le R$ and $|z+\lambda U|\le R$. The density in these coordinates is $N^{-1}q(d\,z)$, with $q(x)=(4\pi)^{-3/2}e^{-|x|^2/4}$. It is uniformly equivalent to $N^{-1}q(0)$ on the first ball. This gives the asserted equivalent for the expectation, even when the average overlap goes to zero. At a single observation time the difference has covariance $2(1+\sigma^2t^2)I_3$, giving the other 2 equivalents.

When $\lambda\to0$ use bounded convergence. When $\lambda\to\infty$ integrate in $w=\lambda U$. The density of $U$ at zero is $(4\pi\sigma^2)^{-3/2}$ and by Fubini $\int A_R(w)\,dw=b_R^2$. This gives the 3 cases.

Put $p=N^{-1}\min(1,\lambda^{-3})$. Given either label the probability of finding a particular partner at both endpoints is at most $Cp$, by bounded densities and the necessary condition $|U|\le 2R/\lambda$. For one endpoint take $p=N^{-1}$. In each case the variance is at most $C(N^2p+N^3p^2)$ by conditioning on the common label, and the mean is of order $N^2p\to\infty$. This proves concentration.

By Proposition \ref{indpaths}, for every fixed $0<\delta<1$ the free tests at $(1-\delta)R$ and $(1+\delta)R$ bound the true tests on events of probability tending to one. This works even for $S_N$, by convexity on the free side. The leading coefficients are continuous in $R$. Letting $\delta$ decrease to zero proves the result.
\end{proof}

For instance at $T=N^{-3/10}$ only a fraction of order $N^{-1/10}$ of the original pairs survive, even when we check just the 2 endpoints. Yet the 2 lists have asymptotically the same length.

\subsection*{The energy of a pair}

Let us now be more demanding about the neighbors we count. We begin at time zero with independent positions of bounded continuous probability density $\rho$, and independent velocities of bounded continuous density $g$, independent also of the positions. As before the masses are $1/N$ and the gravitational constant is $1$.

Silverman and Brown \cite{SB} obtained Poisson limits for rare geometric events, including short distances. Here the relevant set of differences lies in 6 dimensions. A pair of particles of mass $1/N$, considered on its own, has reduced mass $1/(2N)$. Its internal energy is therefore
\[
 \frac{|V_i-V_j|^2}{4N}-\frac1{N^2|X_i-X_j|}.
\]
In the full system this quantity can change because the other particles exert different forces on the 2 partners.

\begin{prop}\label{indpoi}
Let $R>0$ be fixed. Count unordered pairs with $|X_i-X_j|\le R N^{-1/3}$ and negative internal energy. The count converges in law to a Poisson variable of mean
\[
 \frac{128\pi^2}9 R^{3/2}\int_{\mathbb R^3}\rho(x)^2\,dx
                       \int_{\mathbb R^3}g(v)^2\,dv .
\]
In particular the fraction of labels in such pairs tends to zero in probability.
\end{prop}
\begin{proof}
Put $z=N^{1/3}(X_j-X_i)$ and $w=N^{1/3}(V_j-V_i)$. Conditional on $(X_i,V_i)=(x,v)$ the probability for a partner is
\[
 N^{-2}\int_{\{|z|\le R,\ |z||w|^2<4\}}
 \rho(x+N^{-1/3}z)g(v+N^{-1/3}w)\,dz\,dw .
\]
The volume of the domain is
\[
 \int_0^R4\pi s^2\,\frac{4\pi}{3}\left(\frac4s\right)^{3/2}ds
 =\frac{256\pi^2}9 R^{3/2}.
\]
Dominated convergence and the number of unordered pairs give the stated mean. The conditional probability is uniformly $O(N^{-2})$. In a factorial moment of order $m$ the terms with disjoint pairs therefore give the $m$-th power of the limiting mean by independence. For a graph of $l$ vertices and $c$ components, integrate along a spanning forest as in Lemma \ref{rare}. The total is $O(N^l N^{-2(l-c)})=O(N^{2c-l})$. The edges in a factorial moment are distinct, so a shared vertex implies $l>2c$. This proves convergence of all factorial moments to those of the Poisson law. Each pair accounts for at most 2 labels.
\end{proof}

We return to the independent Gaussian cloud with $\sigma>0$ fixed. For each time $t$ let $\mathcal B_N(t)$ be the set of unordered pairs with
\[
 |x_i(t)-x_j(t)|\le Rd,\qquad
 |x_i(t)-x_j(t)|\,|x_i'(t)-x_j'(t)|^2<4/N,\qquad d=N^{-1/3}.
\]
It is tempting to follow just the few pairs in $\mathcal B_N(0)$. This would miss the possibility that a close passage might add a new pair to the list.

\begin{thm}\label{warmlist}
For every fixed $R,\sigma>0$ and $T=N^{-\alpha}$ with $2/7<\alpha<1/2$ we have
\[
 P\big(\mathcal B_N(t)=\mathcal B_N(0)\text{ for all }0\le t\le T\big)\to1 .
\]
The common count converges in law to a Poisson variable of mean $2R^{3/2}/(9\pi\sigma^3)$.
\end{thm}
\begin{proof}
Use the event of Lemma \ref{indgood} and Proposition \ref{indpaths}. All free separations exceed $N^{-1}$ there for large $N$, by the lower bound on $d_{ij}$ in the proof of that lemma for initially close pairs and the speed bound for the others. We will apply probability estimates to functions of the free data before imposing this event.

First we bound the change in relative velocity due to the other particles. Suppose that the 2 free paths stay within $b$ of one another, $0<b<1/2$. Put
\[
 H_b(y)=\min\{|y|^{-2},b|y|^{-3},N^2\},\qquad
 J_k=\int_0^T\big(H_b(x_i^0-x_k^0)+H_b(x_j^0-x_k^0)\big)\,dt .
\]
On our event the total contribution in absolute value up to any time is at most
$C N^{-1}\sum_{k\ne i,j}J_k$. Indeed the actual pair stays within $2b$. Use the bound on the derivative of the force when both distances to $k$ exceed $4b$, and the sum of the 2 force bounds otherwise. In the latter case both distances are at most $6b$. Free and actual distances are comparable and the truncation at $N^2$ is harmless.

Given labels $i,j$ (their full initial data), the $J_k$ are independent for any $b$ fixed by those data. Uniformly in the 2 labels we have the conditional bounds
\[
 E(J_k\mid i,j)\le CTb(1+|\log b|),\qquad
 E(J_k^2\mid i,j)\le CT\log N .
\]
For the first, use bounded spatial densities and integrate over radii up to $b$, from $b$ to $1$, and beyond $1$. For the second, square each endpoint integral separately. The expected product at 2 times $t,v$ for the same endpoint $i$ is at most $C\min(N,|t-v|^{-1})$. Indeed Cauchy-Schwarz gives the first bound since
\[
 \int_{\mathbb R^3}\min(N^2,|x|^{-2})^2\,dx=O(N).
\]
For the other bound, condition also on $V_k$ and integrate in $X_k$ using the bounded density. For $z=(t-v)(V_i-V_k)\ne0$ the integral is bounded by a constant times
\[
 \int_{\mathbb R^3}|x|^{-2}|x-z|^{-2}\,dx=C/|z|
\]
by scaling, since both singularities and the tail are integrable. Averaging $|V_i-V_k|^{-1}$ over $V_k$ gives a uniform bound. Integration in the 2 times proves the estimate.

Write $D=\min_{[0,T]}|x_i^0-x_j^0|$ and $u=|V_i-V_j|$. A pair which qualifies at some time must have $D\le 2Rd$. We first exclude fast approaches, using dyadic intervals $s\le u<2s$ from $Md$ up to $2\log N$, with $M$ large. In such an interval the expected number of pairs with $D\le h$ is at most
\[
 CN^2s^3(h^3+Tsh^2)
\]
by the tube volume and bounded velocity density. Take $h=K/(Ns^2)$ with a large fixed constant $K$. Summing gives at most $C_K(M^{-3}+T\log N)$. Discard these pairs.

For the remaining pairs the mutual contribution to the change in relative velocity is bounded by $C/(NuD)\le Cs/K$ by integration along the free line as in Proposition \ref{indpaths}. Yet to qualify they must have relative speed at most $\sqrt{8/(ND)}\le s\sqrt{8/K}$. Choose $K$ so large that the other particles must supply a change of at least $s/2$.

For a candidate with $D\le2Rd$ use $b=2Rd+2Ts$ in the preceding estimates. The conditional mean of $C N^{-1}\sum J_k$ is $o(s)$ uniformly, since $b/s$ is bounded and $T\log N\to0$. Chebyshev's inequality gives conditional probability at most $CT\log N/(Ns^2)$ of reaching $s/2$. The candidate test depends only on the 2 labels. Multiplying by the tube bound at $h=2Rd$ and summing over the dyadic intervals gives at most
\[
 C(\log N)^p\big(T+N^{1/3}T^2\big)=o(1).
\]
Thus the upper limit of the probability of any fast pair ever qualifying is at most $C_K M^{-3}$.

For $u\le Md$ set $z=(X_i-X_j)/d$ and $w=(V_i-V_j)/d$. Every possible qualifying pair lies in the box $|z|\le 2R+1$, $|w|\le M$ for large $N$. The expected counting measure in this box has uniformly bounded density since $N^2d^6=1$. Hence we can discard arbitrarily thin neighborhoods of the 3 null sets
\[
 z=0,\qquad |z|=R,\qquad |z||w|^2=4
\]
at arbitrarily small probability cost for fixed $M$.

On the remaining compact set the relative position divided by $d$ is $z+o(1)$ uniformly in time, by Proposition \ref{indpaths} and $TM\to0$. The mutual contribution to relative velocity is $O(T/(Nd^2))=O(Td)$. For the other particles take $b=C_Rd$ in the first conditional estimate. The bound is $O(Td\log N)=o(d)$. Markov's inequality and the bounded expected number of candidates imply that the scaled relative velocities are $w+o_P(1)$ uniformly over these candidates and times. Both tests consequently keep their initial answers. Remove the discarded neighborhoods and then let $M\to\infty$.

Finally Proposition \ref{indpoi} gives the mean since the 2 squared density integrals are $(4\pi)^{-3/2}$ and $(4\pi\sigma^2)^{-3/2}$. This proves the theorem.
\end{proof}

Together with Theorem \ref{retain} at $\alpha=3/10$ this gives Theorem E. Most ordinary neighbors have changed. The much shorter list obtained with the energy test has stayed exactly the same.

The situation changes if the initial velocity dispersion decreases with $N$. The relevant scale follows directly from the two-body energy. For the next result the $W_i$ have the fixed density $g$, the velocities are $V_i=s_N W_i$ with $s_N>0$, and $X,W,W'$ are independent of respective densities $\rho,g,g$.

\begin{prop}\label{indcold}
Assume that $N^{1/3}s_N\to a$ in $[0,\infty]$. The fraction of labels having at least one neighbor within $R N^{-1/3}$ with negative internal energy converges in probability to
\[
 E\left(1-\exp\left[-\rho(X)
 \int_{|z|\le R}P\big(a^2|W'-W|^2|z|<4\mid W\big)\,dz\right]\right).
\]
The conditional probability inside the integral is read as $1$ for $a=0$ and $0$ for $a=\infty$ almost everywhere.
\end{prop}
\begin{proof}
Fix a label with data $(x,w)$. The probability for one particular partner is $p_N$, with
\[
 Np_N=\int_{|z|\le R}\rho(x+N^{-1/3}z)
 P\big((N^{1/3}s_N)^2|W'-w|^2|z|<4\big)\,dz .
\]
The integral converges by dominated convergence. The probability of no partner is $(1-p_N)^{N-1}$, giving the desired expectation. For 2 fixed distinct positions the 2 spatial balls are eventually disjoint. Conditional on the 2 labels, the probability of neither finding a partner is then $(1-p_N-p_N')^{N-2}$. Its limit is the product of the 2 conditional limits. Integrating gives vanishing covariance, hence convergence in probability of the fraction.
\end{proof}

This last calculation also helps explain the difference between independent velocities and velocities sampled from a smooth field. At a separation of order $N^{-1/3}$, a field with bounded derivative automatically gives a velocity difference of order at most $N^{-1/3}$. Independent velocities of fixed dispersion typically differ by order one. We can now compute the effect of that difference.

\section{Velocity fields and persistent neighbors}

Let us put a velocity field back into the last calculation. Let $u$ be a continuously differentiable vector field on $\mathbb R^3$. Take independent $X_i$ of bounded continuous density $\rho$, and take an independent sample $W_i$ of bounded continuous density $g$. Put
\[
 V_i=u(X_i)+s_N W_i,\qquad s_N\ge0 .
\]
Write $X,W,W'$ for independent random vectors with densities $\rho,g,g$. The test concerns negative internal energy at time zero with masses $1/N$ and $G=1$.

\begin{thm}\label{fieldenergy}
If $N^{1/3}s_N\to a\in[0,\infty]$, the limiting fraction of labels with a partner within $RN^{-1/3}$ and with negative internal energy is
\[
 E\big(1-\exp(-\rho(X)M_a(X,W))\big),
\]
in probability, where for $a<\infty$ we put
\[
 M_a(x,w)=\int_{|z|\le R}
 P\big(|Du(x)z+a(W'-w)|^2|z|<4\big)\,dz .
\]
We have $M_\infty=0$, and in the absence of independent noise the formula becomes
\[
 M_0(x,w)=\frac13\int_{S^2}\min\left\{R^3,\frac4{|Du(x)n|^2}\right\}\,dn ,
\]
where $dn$ is surface area and the quotient is taken as infinity for $Du(x)n=0$.
\end{thm}
\begin{proof}
Given $(X_i,W_i)=(x,w)$, write $X_j=x+N^{-1/3}z$. The scaled velocity difference is
\[
 N^{1/3}\big(u(x+N^{-1/3}z)-u(x)\big)+N^{1/3}s_N(W_j-w).
\]
Its first term converges to $Du(x)z$. For $0<a<\infty$ the boundary of the limiting inequality has conditional probability zero for $z\ne0$, by absolute continuity. For $a=\infty$ the norm tends to infinity almost surely. For $a=0$ put $z=bn$. The condition becomes $b^3|Du(x)n|^2<4$, with at most one boundary point on each ray. Radial integration gives the last formula. Dominated convergence and the 2 disjoint balls argument of Proposition \ref{indcold} finish the proof.
\end{proof}

We can now compare the 2 roles played by the derivative of the velocity field. For free overtaking we look for a zero of $\det(I_3+tDu)$. For the energy test the matrix is $(Du)^tDu$. In particular changing $u$ to $-u$ leaves the last integral unchanged. For example $u(q)=q$ and $u(q)=-q$ have the same initial internal energies for every pair. In free motion one doubles the distances in unit time and the other sends all the particles to the origin.

\subsection*{Which eigenvalues do we see?}

Let us make the comparison more precise. Suppose $u$ is smooth with $Du$ symmetric. Write $\lambda_1\ge\lambda_2\ge\lambda_3$ for the eigenvalues of $-Du$. Suppose $\lambda_1$ has a nondegenerate maximum $1$ at the origin, with $\lambda_2(0)<1$. Take a smooth initial density supported sufficiently near zero, positive there. Put
\[
 P=(1-\lambda_2(0))(1-\lambda_3(0)),\qquad H_*=-\tfrac12 D^2\lambda_1(0).
\]
In the energy test of Theorem \ref{fieldenergy} with $a=0$ we see the squares of the 3 eigenvalues. In free motion the largest eigenvalue sets the time of the first overtaking. What do the other 2 do?

\begin{prop}\label{eigentrans}
For the field above, the coefficient of $\log(1/r)$ in the normalized pair probability of Theorem \ref{isolated} satisfies
\[
 L_t\sim\frac{4\pi\rho(0)^2}{P\sqrt{\det H_*}}\sqrt{t-1}
\]
as $t$ decreases to $1$ from above.
\end{prop}
\begin{proof}
In the original labels the Jacobian $J_t=\det(I_3+tDu)$ factors as $(1-t\lambda_1)$ times a smooth factor equal to $P$ at $(t,q)=(1,0)$. Indeed the first eigenvalue is simple, even if the other 2 coincide. Thus $-\partial_t J_t(0)|_{t=1}=P$ and $\tfrac12 D^2J_1(0)=PH_*$.

Rotate both spaces into an eigenbasis at the origin. Change labels by keeping the first coordinate and taking the last 2 coordinates of the image. This is locally invertible since its derivative $B$ at time $1$ and label zero has determinant $P>0$. In the new coordinates the density and Jacobian are both divided by the determinant of the label change. Since $J_1$ and its gradient vanish at zero, the data of Theorem \ref{isolated} become
\[
 \rho_1(0)=\rho(0)/P,\qquad \alpha=1,\qquad H=(B^{-1})^t H_* B^{-1}.
\]
In particular $\det H=\det H_*/P^2$. Substitution gives the formula.
\end{proof}

Thus even in a count which pays no attention to direction we can see the 2 transverse factors and the curvature of the largest eigenvalue as a function of position.

\subsection*{Following cold neighbors}

Can we keep the same partner for a while? We now follow the particles in Theorem \ref{fieldenergy} under the exact Newtonian equations, with masses $1/N$ and $G=1$. Put
\[
 d=N^{-1/3},\qquad T=N^{-\alpha},\qquad \alpha>1/4 .
\]
Keep the bounded continuous position density $\rho$, assume that $u$ is of class $C^1$ with bounded derivative, and take independent standard Gaussian $W_i$, independent of the positions. We use
\[
 V_i=u(X_i)+s_N W_i,\qquad s_N>0,\qquad s_N/d\longrightarrow a\in[0,\infty).
\]
We call these data cold because 2 particles a distance $d$ apart typically differ in velocity by at most order $d$. Even when $a=0$ we retain a density in phase space at every finite $N$.

There is a difficulty with the very closest pairs. At a separation $s$ their mutual attraction alone can change the separation appreciably in time of order $\sqrt{Ns^3}$. For $s=N^{-2/3}$ this gives $N^{-1/2}$, which can be much shorter than our observation time. We shall follow the centers of these pairs and allow the 2 partners to move rapidly around one another.

\begin{lem}\label{coldpaths}
With probability tending to $1$ the motion exists without collision through $T$. For every fixed $R>0$ we have
\[
 \sup_{t\le T}\ \max_{i<j:\,|X_i-X_j|\le Rd}
 \frac{|x_i(t)-x_j(t)-X_i+X_j|}{d}\longrightarrow0
\]
in probability, with zero for an empty maximum.
\end{lem}
\begin{proof}
Choose $1/6<\kappa<2\alpha/3$, put $b=dN^{-\kappa}$ and write $s_{ij}=|X_i-X_j|$, $L=\log N$. Mark all pairs with $s_{ij}\le b$. With probability tending to one no label has 2 other labels within $100b$, since the expected number of such triples is at most
\[
 CN^3b^6=CN^{1-6\kappa}.
\]
Thus the marked pairs are disjoint, and the distance from either partner to any third particle exceeds $100b$ initially.

On events of probability tending to one $\max_i|W_i|\le L$, and uniformly in $i$ we have
\[
 F_i=\frac1N\sum_{s_{ij}>b}s_{ij}^{-2}\le CL^p(1+dN^{2\kappa}),
 \qquad
 \Lambda_i=\frac1N\sum_{s_{ij}>b}s_{ij}^{-3}\le CL^p N^{3\kappa}.
\]
Indeed, conditional on $X_i$, the number within $r$ has mean at most $CNr^3$. The binomial estimate of Section 5 gives the bound $C(Nr^3+L)$ simultaneously at dyadic radii from $b$ up to $2$. Sum over the shells and bound the contribution beyond distance $1$ by $1$.

For each unmarked particle and each marked center of mass draw the straight line with its initial position and velocity. Until a first failure, suppose these particles and centers are within $b/10$ of their lines and every marked distance is at most twice its initial value. In free motion each relative position changes by at most $CT(s_{ij}+dL)$, which is $o(s_{ij})$ for $s_{ij}>b$ and $o(b)$ otherwise. Consequently every unmarked distance remains comparable to its initial value. Indeed 2 single particles have total error at most $b/5$, and any pair involving a marked particle and a third particle has the gap $100b$ to absorb errors of order a few times $b$.

The mutual forces cancel in the acceleration of a center. Thus the deviations from the lines are bounded by
\[
 CT^2\max_i F_i\le CL^p T^2(1+dN^{2\kappa})=o(b),
\]
using $2\kappa>1/3$ and $3\kappa<2\alpha$.

For a marked pair put $s=s_{ij}$ and $y=x_i-x_j$. The force difference estimate of Section 5 gives
\[
 y''=-\frac{2y}{N|y|^3}+f,\qquad |f|\le C(\Lambda_i+\Lambda_j)|y|.
\]
Its internal energy multiplied by $2N$ is $E=|y'|^2/2-2/(N|y|)$. We have $NsE(0)=-2+o(1)$ uniformly, since $Nbd^2L^2=o(1)$. While $E<0$ we have $|y'|\le2/\sqrt{N|y|}$ and $E'=y'\cdot f$. Hence
\[
 Ns|E(t)-E(0)|\le CT(\Lambda_i+\Lambda_j)\sqrt{Ns^3}
 \le CL^p TN^{3\kappa/2}=o(1).
\]
Thus $E$ stays negative and $|y|\le(1+o(1))s$. These strict improvements hold as long as the solution is regular.

It remains to exclude a marked collision, including simultaneous collisions. For the full Newtonian problem the initial data leading to a collision form a null set, by Saari \cite{Saari} and Fleischer and Knauf \cite{FK}. We also have to exclude singularities without collision, so we give a direct argument. For this step fix $N$ and the list of marked pairs, bound the initial positions and velocities by $m$ and the initial distances below by $1/m$. We will let $m$ increase. Up to a possible singularity the positions, the velocities of single particles and centers, and the absolute values of the marked energies are bounded by $C_{N,m}$. At any fixed time the law restricted to initial data still giving a regular motion has density bounded by a constant depending on $N,m$. Indeed the initial density is bounded and the flow is injective with Jacobian $1$, since the vector field has divergence zero in phase space.

Use center and relative coordinates for every marked pair. For fixed $y$ the volume of relative velocities $v$ satisfying
\[
 \left|\frac{|v|^2}2-\frac{2}{N|y|}\right|\le C_{N,m}
\]
is at most $C'_{N,m}(1+|y|^{-1/2})$ by subtracting volumes of balls. This is integrable over bounded $y$ and costs $O_{N,m}(\delta^{5/2})$ when $|y|\le2\delta$. Thus at a given time the probability of a specified marked separation this small is $O_{N,m}(\delta^{5/2})$ on the restricted event, even after integrating over all other marked pairs.

Since $|y|^{3/2}$ has bounded time derivative by the negative energy bound, any approach within $\delta$ is detected within $2\delta$ at a preceding grid time with mesh $c_N\delta^{3/2}$, for $c_N$ small enough. The union bound costs $O_{N,m}(\delta)$. Let $\delta$ tend to zero and remove the restrictions by countable union. A finite singular endpoint would require arbitrarily small distances, so this proves existence on the stated events up to a null set. Finally each particle is within $O(b)$ of its own free line, also for the marked partners. The relative free displacement for $s_{ij}\le Rd$ is $O(TdL)=o(d)$, as desired.
\end{proof}

We can now ask how many pairs pass both the distance and energy tests throughout the interval. Fix $R>0$. Let $P_N$ count unordered pairs staying within $Rd$ and keeping strictly negative internal energy for all $0\le t\le T$. Let $H_N$ count the labels belonging to at least one such pair. Use zero if the solution fails to exist through $T$.

\begin{thm}\label{coldkeep}
Under the cold assumptions above we have
\[
 \frac{P_N}{N}\longrightarrow\frac12 E\big(\rho(X)M_a(X,W)\big),\qquad
 \frac{H_N}{N}\longrightarrow E\big(1-\exp(-\rho(X)M_a(X,W))\big)
\]
in probability, with $M_a$ as in Theorem \ref{fieldenergy}. The fraction of initially qualifying pairs which pass both tests throughout the interval tends to $1$ in probability.
\end{thm}
\begin{proof}
First test at time zero only. The conditional partner probability multiplied by $N$ tends to $\rho(X)M_a(X,W)$ by the calculation in Theorem \ref{fieldenergy}, and is uniformly bounded. Thus the initial pair count divided by $N$ has the stated limiting mean. Its variance is $O(1/N)$ since disjoint pairs are independent and 2 pairs sharing a label have joint probability $O(N^{-2})$. The initial label limit is Theorem \ref{fieldenergy}.

Pairs involving a marked label and a third particle within $Rd$ initially have expected number at most $CN^3b^3d^3=o(N)$. Marked partners themselves keep negative energy and stay within $2b<Rd$ by the lemma and its proof. For 2 single particles initially within $Rd$ the same force difference estimate, including their mutual attraction separately, gives $\sup_{t\le T}|x_i'(t)-x_j'(t)-V_i+V_j|\le C_R T d(\Lambda_i+\Lambda_j)$. Here the mutual term is absorbed since $s_{ij}>b$ and its force is bounded by $C/(Ns_{ij}^2)$. We have $E(N^{-1}\sum_i\sum_{j\ne i:\,s_{ij}\le Rd}\Lambda_i)=O(L)$. Indeed, conditional on $X_i$ the terms in $\Lambda_i$ from labels other than $j$ are independent of the distance test and have total conditional mean $O(L)$. The term from $j$ itself contributes at most $C\int_b^{Rd}dr/r$ after summation. Thus for every fixed tolerance the change of relative velocity in units of $d$ exceeds it for only $o_P(N)$ of these pairs.

Write $z=(X_i-X_j)/d$ and $w=(V_i-V_j)/d$. The initial tests are $|z|\le R$ and $|z||w|^2<4$. We may restrict $w$ to a large ball and exclude thin layers around the 2 boundaries at arbitrarily small cost in expected count divided by $N$, in the limit. Indeed the change of variables in Theorem \ref{fieldenergy} gives Gaussian tails uniformly for $|z|\le R$ and the limiting boundaries have measure zero, also for $a=0$ by radial integration. On the remaining compact set both tests persist under sufficiently small changes of $z,w$. The lemma and the velocity estimate therefore give only $o_P(N)$ losses. Each lost pair costs at most 2 labels, and the limiting initial pair count divided by $N$ is positive.
\end{proof}

The smallest triples and the typical pairs suggest 2 ways of extending this result. The expected number of triples with both partners within $s$ of their center is of order $N^3s^6$, which gives distance $N^{-1/2}$ and time $\sqrt{Ns^3}=N^{-1/4}$. One could try to prove the same limits at $T=cN^{-1/4}$ for fixed $c>0$, allowing isolated triples to evolve and estimating their effect on the other particles.

For a typical cold pair the relative speed and the separation are both of order $N^{-1/3}$, so the natural observation time is of order one. With $u=0$, standard Gaussian positions and $s_N\sim aN^{-1/3}$, what fraction of the pairs initially within $RN^{-1/3}$ with negative internal energy stay within $2RN^{-1/3}$ and keep negative internal energy throughout a fixed interval $[0,t]$? Even a positive lower bound in probability would be of interest.

A smooth cloud can produce more close pairs simply by moving mass toward its center. Even if we knew its density at all times we would still have to ask the question of Section 11. Who stayed with whom?


\small
\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}

\bibitem{Arnold} V.I. Arnold, Catastrophe theory, 3rd ed., Springer (1992).

\bibitem{ASZ} V.I. Arnold, S.F. Shandarin and Ya.B. Zel'dovich, The large scale structure of the universe I. General properties. One- and two-dimensional models, Geophys. Astrophys. Fluid Dyn. \textbf{20} (1982), 111-130.

\bibitem{BT} J. Binney and S. Tremaine, Galactic dynamics, 2nd ed., Princeton Univ. Press (2008).

\bibitem{BCEK} J.R. Bond, S. Cole, G. Efstathiou and N. Kaiser, Excursion set mass functions for hierarchical Gaussian fluctuations, Astrophys. J. \textbf{379} (1991), 440-460.

\bibitem{Chandra} S. Chandrasekhar, Stochastic problems in physics and astronomy, Rev. Mod. Phys. \textbf{15} (1943), 1-89.

\bibitem{Doro} A.G. Doroshkevich, Spatial structure of perturbations and origin of galactic rotation in fluctuation theory, Astrophysics \textbf{6} (1970), 320-330.

\bibitem{FP} M. Feistl-Held and P. Pickl, On the mean-field limit for the Vlasov-Poisson system, J. Stat. Phys. \textbf{193} (2026), 129.

\bibitem{FK} S. Fleischer and A. Knauf, Improbability of collisions in $\mathrm{n}$-body systems, Arch. Ration. Mech. Anal. \textbf{234} (2019), 1007-1039.

\bibitem{GHH} J. Goodman, D.C. Heggie and P. Hut, On the exponential instability of $\mathrm{N}$-body systems, Astrophys. J. \textbf{415} (1993), 715-733.

\bibitem{Hall} P. Hall, Central limit theorem for integrated square error of multivariate nonparametric density estimators, J. Multivariate Anal. \textbf{14} (1984), 1-16.

\bibitem{Hoeff} W. Hoeffding, A class of statistics with asymptotically normal distribution, Ann. Math. Statist. \textbf{19} (1948), 293-325.

\bibitem{Hogan} C.J. Hogan, Particle annihilation in cold dark matter micropancakes, Phys. Rev. D \textbf{64} (2001), 063515.

\bibitem{KMT} S. Kanagawa, Y. Mochizuki and H. Tanaka, Limit theorems for the minimum interpoint distance between any pair of i.i.d. random points in $\mathbb R^{\mathrm{d}}$, Ann. Inst. Statist. Math. \textbf{44} (1992), 121-131.

\bibitem{LP} D. Lazarovici and P. Pickl, A mean field limit for the Vlasov-Poisson system, Arch. Ration. Mech. Anal. \textbf{225} (2017), 1201-1231.

\bibitem{LPe} P.L. Lions and B. Perthame, Propagation of moments and regularity for the 3-dimensional Vlasov-Poisson system, Invent. Math. \textbf{105} (1991), 415-430.

\bibitem{McG} R. McGehee, Von Zeipel's theorem on singularities in celestial mechanics, Expo. Math. \textbf{4} (1986), 335-345.

\bibitem{Pf} K. Pfaffelmoser, Global classical solutions of the Vlasov-Poisson system in three dimensions for general initial data, J. Differential Equations \textbf{95} (1992), 281-303.

\bibitem{Plummer} H.C. Plummer, On the problem of distribution in globular star clusters, Mon. Not. R. Astron. Soc. \textbf{71} (1911), 460-470.

\bibitem{PS} W.H. Press and P. Schechter, Formation of galaxies and clusters of galaxies by self-similar gravitational condensation, Astrophys. J. \textbf{187} (1974), 425-438.

\bibitem{Saari} D.G. Saari, Improbability of collisions in Newtonian gravitational systems, Trans. Amer. Math. Soc. \textbf{162} (1971), 267-271.

\bibitem{Saari77} D.G. Saari, A global existence theorem for the four-body problem of Newtonian mechanics, J. Differential Equations \textbf{26} (1977), 80-111.

\bibitem{SCT} S. Saga, S. Colombi and A. Taruya, The gravitational force field of proto-pancakes, Astron. Astrophys. \textbf{678} (2023), A168.

\bibitem{SB} B.W. Silverman and T.C. Brown, Short distances, flat triangles and Poisson limits, J. Appl. Probab. \textbf{15} (1978), 815-825.

\bibitem{Sylos} F. Sylos Labini, Violent and mild relaxation of an isolated self-gravitating uniform and spherical cloud of particles, Mon. Not. R. Astron. Soc. \textbf{423} (2012), 1610-1622.

\bibitem{SN} Teo and ChatGPT, Turnaround in a Newtonian model of supernova ejecta, zenodo:25473627 (2026).

\bibitem{WV} S.D.M. White and M. Vogelsberger, Dark matter caustics, Mon. Not. R. Astron. Soc. \textbf{392} (2009), 281-286.

\bibitem{Xia} Z. Xia, The existence of noncollision singularities in Newtonian systems, Ann. of Math. \textbf{135} (1992), 411-468.

\bibitem{Zel} Ya.B. Zel'dovich, Gravitational instability: an approximate theory for large density perturbations, Astron. Astrophys. \textbf{5} (1970), 84-89.

\end{thebibliography}
\end{document}